\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Stretched-exponential lower bounds for depth-two threshold circuits computing the inner product modulo 3 and the number of triangles modulo 3},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\THR}{\mathrm{THR}}
\newcommand{\enc}{\mathrm{enc}}
\newcommand{\Swap}{\mathrm{SWAP}}
\newcommand{\sr}{\mathrm{sr}}
\newcommand{\rank}{\mathrm{rank}}
\newcommand{\mult}{\mathrm{mult}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\sign}{\mathrm{sign}}
\newcommand{\vote}{\mathrm{vote}}
\newcommand{\Cr}{\mathrm{Cr}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\pw}{\varpi}
\newcommand{\pa}{\mathsf{a}}
\newcommand{\pb}{\mathsf{b}}
\newcommand{\pc}{\mathsf{c}}
\newcommand{\pd}{\mathsf{d}}
\newcommand{\po}{\mathsf{o}}
\newcommand{\pe}{\mathsf{e}}
\newcommand{\pp}{\mathsf{p}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\title{Stretched-exponential lower bounds for depth-two threshold circuits computing the inner product modulo 3 and the number of triangles modulo 3}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
A depth-two threshold circuit has a bottom layer of linear threshold gates with arbitrary real weights and one threshold output gate that reads the inputs and the bottom layer. Let $\omega=e^{2\pi i/3}$. We prove that if such a circuit of size $s$, reading $x,y\in\Z_3^k$ in a binary code, has an output $C(x,y)$ with $|\E[C(x,y)\,\omega^{-x\cdot y}]|\ge\alpha$ for uniform $x,y$, then $\alpha^{-6}\log(2/\alpha)\log^2(2sk)\log(2sk/\alpha)\ge ck^{1/4}$; so $s\ge2^{\Omega(k^{1/12})}$ for constant $\alpha$. Consequently, deciding whether $\sum_jx_jy_j\equiv r\pmod 3$ for $x,y\in\{0,1\}^n$ needs $2^{\Omega(n^{1/12})}$ gates, and deciding whether the number of triangles of an $n$-vertex graph is congruent to $r$ modulo $3$ needs $2^{\Omega(n^{1/6})}$ gates. The proof carries Anthropic's theorem of December 2026 for the inner product modulo $2$ over to the group $\Z_3^k$ and uses its theorem on crossings of tensor networks as given. The constant $c$ is extremely small.
\end{abstract}

\noindent{\small\emph{This note is a preprint. Its results may later be combined into a longer paper on lower bounds for depth-two threshold circuits.}}

\section{Introduction}

A \emph{linear threshold gate} with inputs $z_1,\dots,z_m\in\{0,1\}$ outputs $1$ if $w_1z_1+\dots+w_mz_m\ge w_0$ and $0$ otherwise, where the weights $w_0,\dots,w_m$ are real numbers. A $\THR\circ\THR$ circuit, or depth-two threshold circuit, has a bottom layer of such gates, which read the input bits, and one output gate, which reads the input bits and the bottom layer. Its \emph{size} is its number of gates. This is the model of~\cite[Section~1]{Ant26}. Logarithms written $\log$ have base~$2$.

For the inner product modulo $2$ of two $n$-bit strings, Anthropic's note~\cite[Theorem~1.1]{Ant26} of December 2026 proved that a $\THR\circ\THR$ circuit of size $s$ that agrees with this function on at least a $\frac12+\alpha$ fraction of the inputs satisfies $\alpha^{-6}\log(2/\alpha)\log^2(2sn)\log(2sn/\alpha)\ge cn^{1/4}$, so that $s\ge2^{\Omega(n^{1/12})}$ for constant $\alpha$; that note also has a proof in Lean. Hampton and Khan~\cite{HK26} state, in a preprint of 30 December 2026, the bound $2^{\Omega(n^{1/4})}$ for the same function at constant $\alpha$, derived from the Lean-verified part of~\cite{Ant26} and a new argument that is not formalized.

For the inner product modulo $3$, lower bounds have been given for circuits in which one of the two layers is restricted. Sherstov~\cite[Theorem~1.1]{She08} determined the unbounded-error communication complexity of every function $D(|x\wedge y|)$ of two $n$-bit strings, up to logarithmic factors, as the number of $i\in\{1,\dots,n\}$ with $D(i)\ne D(i-1)$, and notes that this implies lower bounds for circuits with a threshold gate above majority gates~\cite[Section~1.1]{She08}; for $D(i)=[i\equiv0\pmod 3]$ that number is at least $2\floor{n/3}$. Tomar~\cite{Tom26} states lower bounds for circuits whose bottom gates are threshold gates with arbitrary weights and whose output gate is not a threshold gate: if the output gate is an exact real linear combination, then for every $q\ge2$ at least two of the $q$ tests $[\sum_jx_jy_j\equiv a\pmod q]$ need size $2^{\Omega(n)}$~\cite[Theorem~6.10]{Tom26}; and if the output gate counts modulo $m$ and $q$ has a prime factor that does not divide $m$, then, under a condition on the accepting set, the inner product modulo $q$ needs size $2^{\Omega(\sqrt n)}$~\cite[Corollary~7.2]{Tom26}. He remarks that the method does not reach a threshold output gate~\cite[Remark~6.9]{Tom26}. This note treats threshold gates with arbitrary real weights in both layers, as~\cite{Ant26} does for modulus $2$.

Let $\Z_3=\Z/3\Z$, with elements $0,1,2$, and for $x,y\in\Z_3^k$ let $x\cdot y=\sum_{i=1}^kx_iy_i\in\Z_3$. Put $\omega=e^{2\pi i/3}$, so that $\omega^{a}$ is defined for $a\in\Z_3$. A circuit reads elements of $\Z_3$ through a \emph{code}: an integer $p\ge2$ and an injective map $\enc\colon\Z_3\to\{0,1\}^p$. For a circuit $C$ on $2kp$ input bits and $x,y\in\Z_3^k$ we write $C(x,y)\in\{0,1\}$ for the output of $C$ on the input $\enc(x_1)\dots\enc(x_k)\enc(y_1)\dots\enc(y_k)$. The circuit is never evaluated on other inputs. Expectations $\E_{x,y}$ are over independent uniformly random $x,y\in\Z_3^k$.

\begin{theorem}\label{thm:main}
There is an absolute constant $c>0$ such that the following holds for all integers $k\ge1$, $s\ge1$ and $p\ge2$, every injective map $\enc\colon\Z_3\to\{0,1\}^p$ and every real $\alpha>0$. If $C$ is a $\THR\circ\THR$ circuit of size $s$ on $2kp$ input bits and
\[
\bigl|\E_{x,y}\bigl[C(x,y)\,\omega^{-x\cdot y}\bigr]\bigr|\ge\alpha ,
\]
then
\begin{equation}\label{eq:main}
\alpha^{-6}\,\log(2/\alpha)\,\log^2(2sk)\,\log(2sk/\alpha)\;\ge\;c\,k^{1/4}
\end{equation}
and
\begin{equation}\label{eq:mainsize}
\log(2sk)\;\ge\;\Bigl(\frac{c\,\alpha^{6}}{\log^{2}(2/\alpha)}\Bigr)^{1/3}k^{1/12}.
\end{equation}
In particular, $s\ge2^{\Omega(k^{1/12})}$ for every fixed $\alpha$.
\end{theorem}

Two cases of the hypothesis are used below. For $r\in\Z_3$ let $f_r(x,y)=[x\cdot y=r]$. For $x\ne0$ the value $x\cdot y$ is uniform on $\Z_3$, so $\Pr[x\cdot y=0]=\frac13+\frac23\,3^{-k}$ and $\Pr[x\cdot y=r]=\frac13(1-3^{-k})\ge\frac29$ for $r\ne0$. Since $\E[f_r\,\omega^{-x\cdot y}]=\omega^{-r}\Pr[x\cdot y=r]$, a circuit that computes $f_r$ on all of $\Z_3^k\times\Z_3^k$ satisfies the hypothesis with $\alpha=\frac29$. A circuit that agrees with $f_0$ on at least a $\frac23+\alpha$ fraction of the pairs $(x,y)$ satisfies it with this $\alpha$, because $|\E[(C-f_0)\,\omega^{-x\cdot y}]|\le\Pr[C\ne f_0]\le\frac13-\alpha$ and $\E[f_0\,\omega^{-x\cdot y}]\ge\frac13$. The constant function $0$ agrees with $f_0$ on a $\frac23(1-3^{-k})$ fraction of the pairs, so here $\frac23$ plays the part that $\frac12$ plays in~\cite[Theorem~1.1]{Ant26}.

\paragraph{Scope.} Theorem~\ref{thm:main} holds for every $k\ge1$, every size $s$, every code and arbitrary real weights in both layers. Inequality~\eqref{eq:main} is a relation between $s$, $k$ and $\alpha$ and not an order of growth: its left side is at least $1$ for every circuit that satisfies the hypothesis, and the proof gives a constant $c\le2^{-64}$ (the constants are not optimized), so~\eqref{eq:main} has content only for $k>2^{256}$. Likewise, with the constants that the proofs in Section~\ref{sec:cor} give, Corollaries~\ref{cor:ip} and~\ref{cor:tri} carry no information for $n\le2^{120}$: for these $n$ the right side of the inequality is at most $1\le\log(2sn)$ in Corollary~\ref{cor:ip} and negative in Corollary~\ref{cor:tri}. The exponent $\frac1{12}$ is not shown to be best possible.

The corollaries are about circuits that are correct on every input; they give no lower bound for circuits that are correct on most Boolean inputs or on most graphs. The reductions in Section~\ref{sec:cor} use only inputs of a special form, at most a $2^{-n}$ fraction of all inputs, so a circuit that is correct on most inputs may be wrong on every input that they use; and even on those inputs, uniformly random bits do not give uniformly random elements of $\Z_3^k$ (the sum of two random bits takes the values $0,1,2$ with probabilities $\frac14,\frac12,\frac14$).

\begin{corollary}[Boolean inner product modulo $3$]\label{cor:ip}
There is a constant $c>0$ such that for every $n\ge1$ and every $r\in\{0,1,2\}$, every $\THR\circ\THR$ circuit of size $s$ that computes the function $(x,y)\mapsto[\sum_{j=1}^nx_jy_j\equiv r\pmod 3]$ on $\{0,1\}^n\times\{0,1\}^n$ satisfies $\log(2sn)\ge c\,n^{1/12}$.
\end{corollary}

\begin{corollary}[triangles modulo $3$]\label{cor:tri}
There is a constant $c>0$ such that for every $n\ge3$ and every $r\in\{0,1,2\}$ the following holds. Let $T(G)$ be the number of triangles of a graph $G$ on the vertex set $\{1,\dots,n\}$, given by its $\binom n2$ edge variables. Every $\THR\circ\THR$ circuit of size $s$ that computes $[T(G)\equiv r\pmod 3]$ on all such graphs satisfies $\log s\ge c\,n^{1/6}-2\log n$.
\end{corollary}

\paragraph{Idea of the proof.} In outline, a small circuit gives a random real matrix of low rank whose sign pattern, after a random change of phases, correlates with the character table $(\omega^{x\cdot y})$ at every pair (Section~\ref{sec:proofmain}); a polynomial that is a nonzero integer at the character table but vanishes to high order along matrices of low rank plus low Schmidt rank (Section~\ref{sec:ingredients}) shows that this is impossible. The proof in~\cite{Ant26} has three steps: a polynomial $F$ on operators that is nonzero at the operator exchanging two registers but has low degree along operators of small rank or small Schmidt rank, obtained from a theorem on crossings of tensor networks (Theorem~\ref{thm:short} below); a composition $G=F\circ\Phi$ in which $\Phi$ builds the exchange from three copies of the Walsh--Hadamard matrix; and an argument that turns a threshold circuit into a matrix of low Schmidt rank at which $G$ would vanish to high order. We carry out the three steps for the character table $(\omega^{x\cdot y})$ of $\Z_3^k$. In the first step the registers have dimension $3^k$, which is not a power of $2$, while the theorem on crossings concerns wires that carry bits; we apply it after restricting an integer decomposition of the crossing of dimension $3^k$ to subarrays whose sizes are powers of $2$, which changes the length by a bounded amount. In the second step the exchange is built from three conjugates of the character table and one negation, and the denominators of $G$ are powers of $1-\omega$, bounded through the Smith normal form of the $3\times3$ character table over $\Z[\omega]$. In the third step the majority vote over signs becomes a vote for the nearest cube root of unity, with phases of Schmidt rank one.

\paragraph{Proof map.} Theorem~\ref{thm:poly} (the polynomial $F$; Appendix~\ref{app:poly}) uses Theorem~\ref{thm:short} and Lemma~\ref{lem:transfer}. Lemma~\ref{lem:G} (the polynomial $G_3$; Appendix~\ref{app:G}) uses Theorem~\ref{thm:poly}. Theorem~\ref{thm:sign} (matrices of low rank with phases; Appendix~\ref{app:sign}) uses Lemma~\ref{lem:G} and Lemmas~\ref{lem:round}--\ref{lem:srbound}. Proposition~\ref{prop:even} (Theorem~\ref{thm:main} for even $k$) uses Theorem~\ref{thm:sign} and Lemma~\ref{lem:weights}. Corollaries~\ref{cor:ip} and~\ref{cor:tri} use only Theorem~\ref{thm:main}.

\paragraph{Credit and priority.} The method is that of Anthropic's note~\cite{Ant26}. We use its Theorem~7.2 (crossings), Lemma~8.3 (transference), Lemma~10.3 (inverses by matrix polynomials) and Lemma~10.4 (Newman's approximation of the sign) as stated, and our proofs of Theorem~\ref{thm:poly}, Lemma~\ref{lem:G}, Theorem~\ref{thm:sign} and Proposition~\ref{prop:even} follow its proofs of Theorem~8.1, Lemma~9.1, Theorem~10.1 and Theorem~1.1 step by step; the reduction in Section~\ref{sec:proofmain} is the one that~\cite{Ant26} takes from Alman and Williams~\cite{AW17}. The departures are the restriction in Appendix~\ref{app:poly}, the map $\Phi_3$ and the Smith form in Appendix~\ref{app:G}, the integrality step over $\Z[\omega]$ in Lemma~\ref{lem:round}, the vote on phases in Appendix~\ref{app:sign} and the translation by phases in Section~\ref{sec:proofmain}. For circuits with one restricted layer, Sherstov~\cite{She08} and Tomar~\cite{Tom26} came earlier, as described above. To our knowledge, Theorem~\ref{thm:main} and Corollaries~\ref{cor:ip} and~\ref{cor:tri}, for threshold gates with arbitrary weights in both layers, have not been stated before.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Notation.} For a condition $\mathcal C$, the number $[\mathcal C]$ is $1$ if the condition holds and $0$ otherwise. The coefficient of $u^j$ in a polynomial $f$ is written $[u^j]f$. For a matrix $A$, $\norm A$ is the operator norm. The \emph{unit polydisc} is the set of complex vectors whose coordinates have absolute value at most $1$. We use three standard facts. \emph{Cauchy's estimate}: each coefficient of a polynomial in several complex variables, with scalar or matrix values, is bounded in norm by the supremum of the norm of the polynomial on the unit polydisc. \emph{The Schwarz lemma}: if a polynomial $f$ in one variable satisfies $|f(v)|\le C$ for $|v|\le1$ and vanishes at $v=0$ to order at least a real number $e\ge0$, then $|f(v)|\le C|v|^{e}$ for $|v|\le1$. \emph{Hoeffding's inequality}~\cite{Hoe63}: if $X_1,\dots,X_m$ are independent real random variables and each $X_i$ takes values in an interval of length $\ell_0$, then $\Pr[\sum_i(X_i-\E X_i)\ge\lambda]\le\exp(-2\lambda^2/(m\ell_0^2))$ for every $\lambda>0$, and the same bound holds for $\Pr[\sum_i(X_i-\E X_i)\le-\lambda]$.

\paragraph{Networks and crossings.} The following definitions are those of~\cite[Section~7]{Ant26}. A \emph{tensor} on a finite set $V$ of points is a function $T$ on $\prod_{v\in V}A_v$, where the $A_v$ are finite sets; the family $(A_v)$ is its \emph{format}, and $T$ has one argument at each point. Tensors have rational values unless stated otherwise. A \emph{network} consists of nodes and wires. Each wire carries a fixed whole number of bits. An inner wire has two ends at nodes, and an open wire, or \emph{leg}, has one. A node has an \emph{entry} for each assignment of the bits on its wires. The \emph{value} of the network is the function of the bits on the legs that is obtained by multiplying the entries of all nodes and summing over all assignments of the bits on the inner wires. A \emph{network in the plane} is a network whose nodes are at points of $\R^2$; wires may cross. A leg is located at the point of its node, so the value is a tensor on the set of these points. The \emph{length} of the network is the sum, over all inner wires, of the number of bits times the Euclidean distance between the two ends; $|\mathsf{u}\mathsf{v}|$ denotes the distance between the points $\mathsf u$ and $\mathsf v$.

Let $\pa\pc$ and $\pb\pd$ be two nonparallel segments in the plane that cross at a point interior to both, and let $n_1,n_2\ge0$ be integers. The \emph{crossing} $\Cr$ is the tensor on $\{\pa,\pb,\pc,\pd\}$ whose arguments at $\pa$ and $\pc$ are strings of $n_1$ bits and whose arguments at $\pb$ and $\pd$ are strings of $n_2$ bits, with entry $1$ if the strings at $\pa$ and $\pc$ are equal and the strings at $\pb$ and $\pd$ are equal, and entry $0$ otherwise. Its \emph{length} is $L_0=n_1|\pa\pc|+n_2|\pb\pd|$. A tensor of the same format is regarded as a matrix, with columns indexed by the arguments at $\pa,\pb$ and rows by the arguments at $\pc,\pd$, and its operator norm is by definition the operator norm of this matrix.

Informally, the next theorem says that a crossing cannot be written, up to a small error and with small coefficients, through the values of few networks that are all much shorter than the crossing.

\begin{theorem}[{\cite[Theorem~7.2]{Ant26}; formalized in Lean there}]\label{thm:short}
Let $\Cr$ be a crossing of length $L_0$ whose four end points are connected by a tree of segments of total length $L_1$. Let $D,j_0\ge1$ be integers and $\lambda\in\R$. Let $G_1,\dots,G_D$ be the values of networks in the plane with integer entries, with the same legs as $\Cr$ at each of the four points, and of length at most $L_0-\lambda$. Suppose that
\[
\Cr=\sum_{j=0}^{j_0-1}2^j(Y_j+E_j),
\]
where each $Y_j+E_j$ is an integer tensor, each $Y_j$ is a linear combination of $G_1,\dots,G_D$ with coefficients in $\Z[\frac12]$, and
\[
\sum_j\norm{Y_j}\le\Gamma,\qquad\sum_j\norm{E_j}\le\delta,\qquad4\,\Gamma^\theta\delta^{1-\theta}\le1
\]
for some $\Gamma\ge1$, $\delta\in(0,1)$ and rational $\theta\in(0,1)$. Then $\theta\bigl(\lambda-L_1\ceil{\log D}\bigr)<L_1+1$.
\end{theorem}

\paragraph{Integer weights.} The next lemma is the step `The output gate' of~\cite[Section~10.3]{Ant26}, which refers to~\cite{MTT61}; we include the short proof.

\begin{lemma}\label{lem:weights}
Let $q\ge1$ and let $o\colon\{0,1\}^q\to\{0,1\}$ be the function computed by a linear threshold gate. Then there are integers $w_0,\dots,w_q$ of absolute value at most $(q+1)!$ such that $(-1)^{o(z)}\bigl(w_0+\sum_{i=1}^qw_iz_i\bigr)\ge1$ for every $z\in\{0,1\}^q$.
\end{lemma}

\begin{proof}
Let $o(z)=[g(z)\ge0]$ with $g(z)=\sum_iv_iz_i-v_0$ and real $v_i$. Let $\epsilon>0$ be smaller than $-g(z)$ for each of the finitely many $z$ with $g(z)<0$. Then $g+\epsilon/2$ is at least $\epsilon/2$ where $o=1$ and at most $-\epsilon/2$ where $o=0$, so the coefficient vector of $-(2/\epsilon)(g+\epsilon/2)$ lies in the set $\Pi$ of real vectors $w=(w_0,\dots,w_q)$ with $(-1)^{o(z)}(w_0+\sum_iw_iz_i)\ge1$ for all $z$. Write these $2^q$ inequalities as $\langle a_z,w\rangle\ge1$ with $a_z=(-1)^{o(z)}(1,z)$; the vectors $a_z$ span $\R^{q+1}$. Choose $w\in\Pi$ for which the span of the tight vectors $\{a_z:\langle a_z,w\rangle=1\}$ has the largest dimension. If this span were a proper subspace, there would be a vector $u\ne0$ orthogonal to it, and some $a_z$ with $\langle a_z,u\rangle\ne0$; replacing $u$ by $-u$ we may assume $\langle a_z,u\rangle<0$ for some $z$. Let $\mu>0$ be the largest real number with $w+\mu u\in\Pi$. At $w+\mu u$ all old tight vectors remain tight and a new one, not orthogonal to $u$, becomes tight, which contradicts the choice of $w$. So there are $q+1$ linearly independent tight vectors; let $M$ be the matrix with these rows, so that $Mw$ is the all-ones vector. The entries of $M$ lie in $\{0,1,-1\}$. By Cramer's rule, each coordinate of $|\det M|\,w$ is, up to sign, the determinant of a matrix with entries in $\{0,1,-1\}$, hence an integer of absolute value at most $(q+1)!$. As $|\det M|\ge1$, the vector $|\det M|\,w$ lies in $\Pi$.
\end{proof}

\section{The three ingredients}\label{sec:ingredients}

Throughout this section $k\ge1$ is an integer, $Q=3^k$ and $\nu=\log Q=k\log 3$. The elements of $\Z_3^k$ index the standard basis $(e_x)$ of $\C^Q$.

\paragraph{Operators.} Let $t\ge1$ and $d=tQ^2$ (the factor $\C^t$ below holds the $t\times t$ blocks of the block-diagonal matrices; Appendix~\ref{app:sign} chooses $t$). We regard $d\times d$ matrices as operators on the space $(\C^Q\otimes\C^t)\otimes\C^Q$. The \emph{(operator) Schmidt rank} $\sr(S)$ of an operator on this space is the least number of terms in a decomposition $S=\sum_iX_i\otimes X'_i$, where $X_i$ acts on $\C^Q\otimes\C^t$ and $X'_i$ acts on $\C^Q$. It is subadditive and submultiplicative. Let $\Swap$ be the permutation matrix that exchanges the two factors $\C^Q$ and acts as the identity on $\C^t$: it maps $e_x\otimes v\otimes e_y$ to $e_y\otimes v\otimes e_x$.

\begin{theorem}\label{thm:poly}
Let $\nu=k\log3\ge4000$, and let $t\le\nu$ be a power of $2$. For every sufficiently large $N$ there is a homogeneous polynomial $F$ of degree $N$ in the entries of a $d\times d$ matrix, with integer coefficients, such that $F(\Swap)\ne0$ and, for all complex $d\times d$ matrices $A,E,S$ (where $\deg_u$ is the degree in the variable $u$):
\begin{enumerate}[(a)]
\item $|F(A)|\le64^N$ if $\norm A\le1$;
\item $\deg_uF(A+uE)\le64N/\log(d/r)$ if $\rank E\le r$, where $0<r<d$ is real;
\item $\deg_uF(A+uS)\le N/4$ if $\sr(S)\le2^{\sqrt\nu}$.
\end{enumerate}
\end{theorem}

This is~\cite[Theorem~8.1]{Ant26} with the dimension $2^n$ of the two registers replaced by $3^k$ and $n$ replaced by $\nu$. It is proved in Appendix~\ref{app:poly}.

\paragraph{Block-diagonal matrices.} A \emph{block-diagonal matrix} $M$ is an operator on $(\C^Q\otimes\C^t)\otimes\C^Q$ with one complex $t\times t$ block $M(x,y)$ for each pair $(x,y)\in\Z_3^k\times\Z_3^k$: it maps $e_x\otimes v\otimes e_y$ to $e_x\otimes M(x,y)v\otimes e_y$. Its norm is the largest norm of a block, and its rank is the sum of the ranks of the blocks. Its Schmidt rank is the least number $R$ of terms in a decomposition
\begin{equation}\label{eq:blocksr}
M(x,y)=\sum_{i=1}^{R}A_i(x)\,b_i(y)
\end{equation}
with matrix-valued functions $A_i$ and scalar functions $b_i$. Indeed, from~\eqref{eq:blocksr} we get $M=\sum_iX_i\otimes X'_i$ with $X_i=\sum_x e_xe_x^{*}\otimes A_i(x)$ and $X'_i$ the diagonal matrix of $b_i$; conversely, from $M=\sum_{i\le R}X_i\otimes X'_i$ we get~\eqref{eq:blocksr} with $A_i(x)=(e_x^*\otimes I_t)X_i(e_x\otimes I_t)$ and $b_i(y)=e_y^*X'_ie_y$. Sums and products of block-diagonal matrices are formed block by block. We identify a scalar function $f(x,y)$ with the block-diagonal matrix with blocks $f(x,y)I_t$; its Schmidt rank is the rank of the $Q\times Q$ matrix $(f(x,y))$. Let $\chi_3$ be the block-diagonal matrix of the function $\omega^{x\cdot y}$; then $\norm{\chi_3}=1$.

Let $K=3^{-k/2}(\omega^{a\cdot b})_{a,b\in\Z_3^k}$. This matrix is unitary and symmetric, so $K^{-1}=\overline K$. Let $K_1$ and $K_2$ be the operators that apply $K$ to the first and to the second factor $\C^Q$, and let $N_2$ be the operator that applies the permutation $e_y\mapsto e_{-y}$ to the second factor $\C^Q$. For a block-diagonal matrix $M$ define
\[
\Phi_3(M)=N_2\,(K_2MK_2^{-1})(K_1^{-1}MK_1)(K_2MK_2^{-1}),\qquad G_3(M)=F(\Phi_3(M)),
\]
where $F$ is a polynomial as in Theorem~\ref{thm:poly}. Thus $G_3$ is a homogeneous polynomial of degree $3N$ in the entries of the blocks. Its \emph{multiplicity} $\mult(G_3,M)$ at $M$ is the least degree of a term of the polynomial $Y\mapsto G_3(M+Y)$, where $Y$ is block-diagonal. In Appendix~\ref{app:G} we show $\Phi_3(\chi_3)=\Swap$, so $G_3(\chi_3)=F(\Swap)\ne0$. Fix the values for which the proofs in Appendix~\ref{app:G} work:
\[
\varepsilon_0=2^{-256}/3,\qquad g=2445\ceil{\sqrt k},\qquad \pw=1-\omega,\qquad e_*=3084\ceil{\sqrt k}\,N .
\]

\begin{lemma}\label{lem:G}
Let $k$ be even with $\nu=k\log3\ge4000$, let $t\le\nu$ be a power of $2$, and let $N$ and $F$ be as in Theorem~\ref{thm:poly}. The polynomial $G_3$ has the following properties.
\begin{enumerate}[(a)]
\item $G_3(\chi_3)$ is a nonzero integer, and $|G_3(M)|\le64^N\norm M^{3N}$ for all $M$.
\item $\mult(G_3,L+E)\ge N/2$ if $L,E$ are block-diagonal, $\sr(L)\le2^{\sqrt\nu/3}$ and $\rank E\le\varepsilon_0d$.
\item $\pw^{e_*}G_3$ has coefficients in $\Z[\omega]$, and $|\pw^{e_*}|\le2^{gN}$.
\end{enumerate}
\end{lemma}

This is the analog of~\cite[Lemma~9.1]{Ant26}; there the denominators are powers of $2$. It is proved in Appendix~\ref{app:G}.

\begin{theorem}\label{thm:sign}
There is an absolute constant $c>0$, with $c\le2^{-64}$, such that the following holds for all even $k\ge2$, all integers $R\ge1$ and all real $B\ge2$ and $\gamma>0$. Let $(P,\phi,\phi')$ be a random triple in which $P$ is a real $3^k\times3^k$ matrix, with rows and columns indexed by $\Z_3^k$, that always has rank at most $R$ and entries of absolute value in $[1,2^B]$, and $\phi,\phi'\colon\Z_3^k\to\Z_3$ are functions. Suppose that there is a complex number $\beta$ with $|\beta|\ge\gamma$ such that
\begin{equation}\label{eq:signhyp}
\E\bigl[\sign P(x,y)\;\omega^{\phi(x)+\phi'(y)}\bigr]=\beta\,\omega^{x\cdot y}\qquad\text{for every }(x,y)\in\Z_3^k\times\Z_3^k .
\end{equation}
Then
\[
\gamma^{-6}\,\log(2/\gamma)\,(\log B)^2\,\log(2R/\gamma)\;\ge\;c\,k^{1/4}.
\]
\end{theorem}

In Section~\ref{sec:proofmain} the triple comes from a circuit: $P$ from its gates after a random hashing, and $\phi,\phi'$ from a random translation. This is the analog of~\cite[Theorem~10.1]{Ant26}, in which the target is the real matrix $((-1)^{x\cdot y})$ and no phases occur. It is proved in Appendix~\ref{app:sign}.

\section{Proof of Theorem 1.1}\label{sec:proofmain}

\begin{proposition}\label{prop:even}
There is an absolute constant $c_0$ with $0<c_0\le2^{-64}$ such that the conclusion~\eqref{eq:main} of Theorem~\ref{thm:main} holds with $c_0$ in place of $c$ for every even $k\ge2$.
\end{proposition}

\begin{proof}
Let $c_{\ref{thm:sign}}$ be the constant of Theorem~\ref{thm:sign} and put $c_0=c_{\ref{thm:sign}}/128$. Let $k\ge2$ be even, let $C$, $s$, $p$, $\enc$ and $\alpha$ be as in Theorem~\ref{thm:main}, and put $\beta_C=\E_{x,y}[C(x,y)\omega^{-x\cdot y}]$, so that $\alpha\le|\beta_C|\le1$. Then $\log(2/\alpha)\ge1$, $\log^2(2sk)\ge4$ and $\log(2sk/\alpha)\ge2$.

\emph{Small $\alpha$.} If $\alpha<2\cdot3^{-k}$, then $\alpha^{-6}>3^{6k}/64$, so the left side of~\eqref{eq:main} exceeds $3^{6k}/16\ge k^{1/4}$. Assume $\alpha\ge2\cdot3^{-k}$ from now on.

\emph{The gates as comparisons.} On an input $\enc(x_1)\dots\enc(y_k)$, a bottom gate $[\sum_lw_lz_l\ge w_0]$ has the value $[a(x)\ge b(y)]$, where $a(x)$ is the sum of $w_lz_l$ over the input bits $z_l$ that belong to $x$, minus $w_0$, and $b(y)$ is minus the sum of $w_lz_l$ over the input bits that belong to $y$. We call a function of this form, with arbitrary real functions $a,b$ on $\Z_3^k$, a \emph{comparison}. In the output gate, the part of the linear form that reads input bits has the value $\sum_i\varphi_i(x_i)+\sum_i\varphi'_i(y_i)$ with real functions $\varphi_i,\varphi'_i$ on $\Z_3$. Since $\varphi(a)=\varphi(0)+(\varphi(1)-\varphi(0))[a=1]+(\varphi(2)-\varphi(0))[a=2]$ for $a\in\Z_3$, this part is a constant plus a real linear combination of the $4k$ indicators $[x_i=1]$, $[x_i=2]$, $[y_i=1]$, $[y_i=2]$, and each indicator is a comparison (for example $[x_i=1]=[a(x)\ge b(y)]$ with $a(x)=[x_i=1]$ and $b=1$). Hence
\[
C(x,y)=o\bigl(g_1(x,y),\dots,g_{s'}(x,y)\bigr),\qquad s'=s-1+4k,
\]
where $g_1,\dots,g_{s'}$ are comparisons (the $s-1$ bottom gates and the $4k$ indicators) and $o\colon\{0,1\}^{s'}\to\{0,1\}$ is computed by a linear threshold gate. Nothing from here on depends on $p$ or $\enc$. Note that $4k\le s'\le4sk$.

\emph{The bottom layer.} Fix a comparison $[a(x)\ge b(y)]$. The functions $a$ and $b$ take together at most $2\cdot3^k$ values. Replace each value by its position in the increasing order of these values, written with $\ell_0=\ceil{\log(2\cdot3^k)}$ bits $a_1a_2\dots a_{\ell_0}$ and $b_1b_2\dots b_{\ell_0}$, highest bit first. Then
\begin{equation}\label{eq:compare}
[a\ge b]=[a=b]+\sum_{j=1}^{\ell_0}[a_1\dots a_{j-1}=b_1\dots b_{j-1}]\,a_j(1-b_j),
\end{equation}
a sum of $\ell_0+1$ terms (if $a>b$, the only nonzero term of the sum is the one for the first position $j$ where the strings differ, and there $a_j=1$, $b_j=0$). We have $\ell_0+1\le3k$: for $k=2$, $\ell_0=5$, and for $k\ge3$, $\ell_0+1\le3+k\log3\le3+1.6k\le3k$. Put $J=\ceil{4s'(\ell_0+1)/\alpha}$. Replace each equality test $[u=u']$ in~\eqref{eq:compare} by $[f(u)=f(u')]$, where $f$ is a uniformly random function from bit strings into a set of size $J$. Each term then becomes a matrix, with rows indexed by $x$ and columns by $y$, of rank at most $J$, because $[f(u)=f(u')]=\sum_h[f(u)=h][f(u')=h]$; it is wrong at a given pair $(x,y)$ with probability at most $1/J$, because equal strings stay equal and two different strings collide with probability $1/J$. Doing this for every $g_i$, with independent random functions, we obtain random integer matrices $T_1,\dots,T_{s'}$ of rank at most $(\ell_0+1)J$ with entries in $[0,\ell_0+1]$, such that at each pair $(x,y)$, with probability at least $1-s'(\ell_0+1)/J\ge1-\alpha/4$, we have $T_i(x,y)=g_i(x,y)$ for all $i$.

\emph{The output gate.} Let $w_0,\dots,w_{s'}$ be the integers that Lemma~\ref{lem:weights} gives for $o$, and put
\[
P'=2\Bigl(w_0+\sum_{i=1}^{s'}w_iT_i\Bigr)+1,\qquad X=s'+1=s+4k\ge9 .
\]
The entries of $P'$ are odd integers, so their absolute values are at least $1$. They are at most $2(s'+1)!\,(1+s'(\ell_0+1))+1\le2X^X\cdot3kX+1\le7kX^{X+1}\le X^{X+3}$, using $1+s'(\ell_0+1)\le3kX$ and $7k\le2X\le X^2$. As $X\ge9$, we have $X+3\le\frac43X$ and $\log X\le\frac34X$, so $X^{X+3}\le2^{X^2}$. Hence the entries of $P'$ have absolute value in $[1,2^B]$ with $B=X^2$. Since $X\le5sk\le(2sk)^2$, we get $\log B=2\log X\le4\log(2sk)$. The rank of $P'$ is at most $R=s'(\ell_0+1)J+1$. From $s'\le4sk$, $\ell_0+1\le3k$ and $J\le49sk^2/\alpha$ we get $R\le589\,s^2k^4/\alpha$ and $2R/\alpha\le74\,(2sk/\alpha)^4$, so $\log(2R/\alpha)\le7+4\log(2sk/\alpha)\le8\log(2sk/\alpha)$. At every pair $(u,v)$ where all $T_i$ are correct, $w_0+\sum_iw_iT_i(u,v)$ is at least $1$ if $C(u,v)=0$ and at most $-1$ if $C(u,v)=1$, so
\begin{equation}\label{eq:signC}
\sign P'(u,v)=1-2C(u,v).
\end{equation}

\emph{Translation by phases.} Let $x',y'$ be uniformly random elements of $\Z_3^k$, independent of each other and of the random functions $f$. Define
\[
P(x,y)=P'(x+x',y+y'),\qquad\phi(x)=-x\cdot y'-x'\cdot y',\qquad\phi'(y)=-x'\cdot y .
\]
The matrix $P$ arises from $P'$ by permuting rows and columns, so it has the same rank and the same set of entries. By bilinearity, $\phi(x)+\phi'(y)=x\cdot y-(x+x')\cdot(y+y')$. Fix $(x,y)$. Then $(u,v)=(x+x',y+y')$ is uniformly distributed and independent of $f$, and
\[
\E\bigl[\sign P(x,y)\,\omega^{\phi(x)+\phi'(y)}\bigr]=\omega^{x\cdot y}\,\E\bigl[\sign P'(u,v)\,\omega^{-u\cdot v}\bigr]=\beta\,\omega^{x\cdot y},
\]
where $\beta=\E[\sign P'(u,v)\,\omega^{-u\cdot v}]$, with $u,v$ uniform and independent of $f$, does not depend on $(x,y)$. By~\eqref{eq:signC}, at each pair $(u,v)$ the numbers $\sign P'(u,v)$ and $1-2C(u,v)$ differ with probability at most $\alpha/4$, and then by at most $2$. So $|\beta-\E_{u,v}[(1-2C(u,v))\omega^{-u\cdot v}]|\le\alpha/2$. Since $\E_{u,v}[\omega^{-u\cdot v}]=\Pr[u=0]=3^{-k}$, we have $\E_{u,v}[(1-2C)\omega^{-u\cdot v}]=3^{-k}-2\beta_C$ and
\[
|\beta|\ge2\alpha-3^{-k}-\alpha/2\ge\alpha ,
\]
because $|\beta_C|\ge\alpha$ and $\alpha\ge2\cdot3^{-k}$. Theorem~\ref{thm:sign}, applied to $(P,\phi,\phi')$ with $\gamma=\alpha$ and the above $B$ and $R$, gives $\alpha^{-6}\log(2/\alpha)(\log B)^2\log(2R/\alpha)\ge c_{\ref{thm:sign}}k^{1/4}$. With $(\log B)^2\le16\log^2(2sk)$ and $\log(2R/\alpha)\le8\log(2sk/\alpha)$ this is~\eqref{eq:main} with the constant $c_{\ref{thm:sign}}/128=c_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $c=c_0(2/3)^{1/4}$, and let $k$, $s$, $p$, $\enc$, $\alpha$ and $C$ be as in the theorem; the hypothesis gives $\alpha\le1$. For even $k\ge2$,~\eqref{eq:main} holds by Proposition~\ref{prop:even}. For $k=1$ the left side of~\eqref{eq:main} is at least $1\ge c$, because each of its four factors is at least $1$. Let $k\ge3$ be odd. Write $x=(\bar x,x_k)$ and $y=(\bar y,y_k)$ with $\bar x,\bar y\in\Z_3^{k-1}$. Then
\[
\E_{x,y}\bigl[C(x,y)\omega^{-x\cdot y}\bigr]=\frac19\sum_{a,b\in\Z_3}\omega^{-ab}\,\E_{\bar x,\bar y}\bigl[C((\bar x,a),(\bar y,b))\,\omega^{-\bar x\cdot\bar y}\bigr],
\]
so there are $a,b\in\Z_3$ for which the inner expectation has absolute value at least $\alpha$. Fixing the $2p$ input bits of $x_k$ and $y_k$ to $\enc(a)$ and $\enc(b)$ turns each gate of $C$ into a threshold gate on the remaining inputs. The result is a $\THR\circ\THR$ circuit of size $s$ on $2(k-1)p$ input bits that satisfies the hypothesis for $k-1$, which is even and at least $2$. By Proposition~\ref{prop:even},
\[
\alpha^{-6}\log(2/\alpha)\log^2(2s(k-1))\log(2s(k-1)/\alpha)\ge c_0(k-1)^{1/4}\ge c_0(2k/3)^{1/4}=c\,k^{1/4},
\]
and the left side does not decrease when $k-1$ is replaced by $k$. This proves~\eqref{eq:main} for every $k\ge1$.

For~\eqref{eq:mainsize}, note that $\log(2sk)\ge1$ and $\log(1/\alpha)\ge0$, so $\log(2sk/\alpha)=\log(2sk)+\log(1/\alpha)\le\log(2sk)\,(1+\log(1/\alpha))=\log(2sk)\log(2/\alpha)$. Hence~\eqref{eq:main} implies $\alpha^{-6}\log^2(2/\alpha)\log^3(2sk)\ge c\,k^{1/4}$, which is~\eqref{eq:mainsize}. Finally $c\le c_0\le2^{-64}$.
\end{proof}

\section{Proofs of the corollaries}\label{sec:cor}

Let $c$ be the constant of Theorem~\ref{thm:main} and put $\kappa=\bigl(c\,(2/9)^6/\log^2 9\bigr)^{1/3}$, so that $0<\kappa\le1$. By~\eqref{eq:mainsize} with $\alpha=\frac29$ and the remark after Theorem~\ref{thm:main}, for every $k\ge1$, every $r\in\Z_3$ and every code, every $\THR\circ\THR$ circuit $C$ of size $s$ with $C(x,y)=[x\cdot y=r]$ for all $x,y\in\Z_3^k$ satisfies
\begin{equation}\label{eq:exact}
\log(2sk)\ge\kappa\,k^{1/12}.
\end{equation}
In both proofs we use the code $\enc(0)=00$, $\enc(1)=10$, $\enc(2)=11$, for which the element of $\Z_3$ coded by two bits $z_1z_2$ is $z_1+z_2$. We also use that a threshold gate remains a threshold gate when some of its input variables are replaced by constants or identified with one another, since a linear form in the variables becomes a linear form in the remaining variables plus a constant.

\begin{proof}[Proof of Corollary~\ref{cor:ip}]
We show the claim with the constant $\kappa\,8^{-1/12}$. If $n\le3$, then $\log(2sn)\ge1\ge\kappa\,8^{-1/12}n^{1/12}$. Let $n\ge4$ and $k=\floor{n/4}$, so that $n/8\le k\le n$. Let $C$ be a $\THR\circ\THR$ circuit of size $s$ that computes $[\sum_{j\le n}x_jy_j\equiv r\pmod 3]$. Index $4k$ of the coordinates $j$ by the triples $(i,a,b)\in\{1,\dots,k\}\times\{1,2\}^2$. Set $x_j=y_j=0$ for the other coordinates, and for new variables $u_{ia},v_{ib}$ ($1\le i\le k$, $a,b\in\{1,2\}$) set $x_{(i,a,b)}=u_{ia}$ and $y_{(i,a,b)}=v_{ib}$. This gives a $\THR\circ\THR$ circuit $C'$ of size at most $s$ on the $4k$ bits $u_{ia},v_{ib}$, and
\[
\sum_jx_jy_j=\sum_{i=1}^k\sum_{a,b\in\{1,2\}}u_{ia}v_{ib}=\sum_{i=1}^k(u_{i1}+u_{i2})(v_{i1}+v_{i2}).
\]
So, with the code above, $C'(X,Y)=[X\cdot Y=r]$ for all $X,Y\in\Z_3^k$, where $X_i$ is coded by $u_{i1}u_{i2}$ and $Y_i$ by $v_{i1}v_{i2}$. By~\eqref{eq:exact}, $\log(2sn)\ge\log(2sk)\ge\kappa\,k^{1/12}\ge\kappa\,8^{-1/12}n^{1/12}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tri}]
We show the claim with the constant $\kappa\,32^{-1/12}\le1$. If $3\le n\le13$, then $n^{1/6}<2<2\log n$, so $\kappa\,32^{-1/12}n^{1/6}-2\log n<0\le\log s$. Let $n\ge14$, and put $m_1=\floor{n/8}\ge1$, $m_2=n-4m_1$ and $k=m_1m_2$. Then $m_1\ge(n-7)/8$ and $m_2\ge n/2$, so $k\ge(n-7)n/16\ge n^2/32$, and $2k\le n^2$.

Name the $n$ vertices $u_1,u_2,u'_1,u'_2$ for $u\in\{1,\dots,m_1\}$ and $v$ for $v\in\{1,\dots,m_2\}$. Consider the graphs $G$ in which, for every $u$, all four pairs $u_au'_b$ ($a,b\in\{1,2\}$) are edges; the pairs $u_av$ and $vu'_b$ are free, with edge variables $\xi_{u_av}$ and $\xi_{vu'_b}$; and every other pair is a non-edge. Such a graph has three classes of vertices, $\{u_a\}$, $\{v\}$ and $\{u'_b\}$, with no edge inside a class. Hence each of its triangles has one vertex in each class, and is of the form $\{u_a,v,w'_b\}$ with $u,w\in\{1,\dots,m_1\}$, where $u_a$ is adjacent to $w'_b$ exactly when $w=u$. Therefore
\[
T(G)=\sum_{u,v}\sum_{a,b\in\{1,2\}}\xi_{u_av}\,\xi_{vu'_b}=\sum_{u,v}(\xi_{u_1v}+\xi_{u_2v})(\xi_{vu'_1}+\xi_{vu'_2}).
\]
Let $C$ be a $\THR\circ\THR$ circuit of size $s$ that computes $[T(G)\equiv r\pmod 3]$ on all graphs with $n$ vertices. Fixing the edge variables of the pairs that are not free gives a $\THR\circ\THR$ circuit $C'$ of size $s$ on the $4k$ free variables. With the code above, $C'(X,Y)=[X\cdot Y=r]$ for all $X,Y\in\Z_3^k$, where the coordinates are indexed by the pairs $(u,v)$, $X_{uv}$ is coded by $\xi_{u_1v}\xi_{u_2v}$ and $Y_{uv}$ by $\xi_{vu'_1}\xi_{vu'_2}$. By~\eqref{eq:exact},
\[
\log s+2\log n\ge\log(2sk)\ge\kappa\,k^{1/12}\ge\kappa\,32^{-1/12}n^{1/6}.\qedhere
\]
\end{proof}

\section{Open questions}

\begin{question}
Does Theorem~\ref{thm:main} hold with~\eqref{eq:mainsize} replaced by $\log(2sk)\ge c(\alpha)\,k^{1/4}$? This is the exponent that~\cite{HK26} states for the inner product modulo $2$; with it, the exponents $\frac1{12}$ and $\frac16$ of Corollaries~\ref{cor:ip} and~\ref{cor:tri} would become $\frac14$ and $\frac12$.
\end{question}

\begin{question}
Is there a constant $\delta>0$ such that every $\THR\circ\THR$ circuit that agrees with $[\sum_{j\le n}x_jy_j\equiv0\pmod 3]$ on a $1-\delta$ fraction of $\{0,1\}^n\times\{0,1\}^n$ has size $2^{n^{\Omega(1)}}$? Theorem~\ref{thm:main} gives this for uniformly random elements of $\Z_3^k$ in a binary code, not for uniformly random bits.
\end{question}

\appendix

\section{The polynomial: proof of Theorem 3.1}\label{app:poly}

The proof follows that of~\cite[Theorem~8.1]{Ant26}. The step that is new is the restriction map of Section~\ref{sec:restrict}, which is applied to the decomposition~\eqref{eq:tele} before Theorem~\ref{thm:short} is used. Fix $k$ and $t$ as in Theorem~\ref{thm:poly}; so $Q=3^k$, $\nu=\log Q\ge4000$, $t\le\nu$ is a power of $2$ and $d=tQ^2$. Let $N\ge1$. Let $I=\Z_3^k\times\{1,\dots,t\}\times\Z_3^k$, a set of $d$ elements that indexes the rows and the columns of a $d\times d$ matrix.

\subsection{Polynomials as functionals}

A tensor in $(\R^{d\times d})^{\otimes N}$ is an array with entries $T(\rho_1,\gamma_1,\dots,\rho_N,\gamma_N)$, $\rho_i,\gamma_i\in I$. We view it as a $d^N\times d^N$ matrix with rows indexed by $(\rho_1,\dots,\rho_N)$ and columns by $(\gamma_1,\dots,\gamma_N)$, and $\norm T$ is the operator norm of this matrix. Let $\Sym$ be the space of tensors that are invariant under the permutations of the $N$ pairs $(\rho_i,\gamma_i)$, and $\Sym_\Z$ its subgroup of tensors with integer entries. For a $d\times d$ matrix $A$ of variables, the entries of $A^{\otimes N}$ are the monomials of degree $N$ in these variables. For such a monomial $\mu$ let $\epsilon_\mu\in\Sym_\Z$ be the coefficient of $\mu$ in $A^{\otimes N}$, the array with entry $1$ at the positions where $A^{\otimes N}$ has the entry $\mu$ and $0$ elsewhere. The tensors $\epsilon_\mu$ have disjoint supports; they form a basis of $\Sym$ and a $\Z$-basis of $\Sym_\Z$. So the dimension $D_0$ of $\Sym$ is the number of monomials of degree $N$ in $d^2$ variables, which is at most $(N+1)^{d^2}$. A real homogeneous polynomial $F=\sum_\mu f_\mu\,\mu$ of degree $N$ is identified with the linear functional on $\Sym$ with $\langle F,\epsilon_\mu\rangle=f_\mu$. Then $F(A)=\langle F,A^{\otimes N}\rangle$ for every complex matrix $A$, where the functional is extended to complex tensors by linearity, and $F$ has integer coefficients if and only if it takes integer values on $\Sym_\Z$.

Let $m_S=\floor{2^{\sqrt\nu}}$. Let $A$, $P$, $P'$, $X_l$ and $X'_l$ ($1\le l\le m_S$) be matrices of distinct variables, of sizes $d\times d$, $d\times r$, $r\times d$, $tQ\times tQ$ and $Q\times Q$. Let $\cG\subset\Sym_\Z$ be the set of the coefficients of all monomials in
\begin{align}
&[u^j]\,(A+uPP')^{\otimes N},&&\text{$r$ an integer},\ 1\le r<d,\quad 64N/\log(d/r)<j\le N,\label{eq:genrank}\\
&[u^j]\,\Bigl(A+u\sum_{l=1}^{m_S}X_l\otimes X'_l\Bigr)^{\otimes N},&&N/4<j\le N,\label{eq:genschmidt}
\end{align}
and let $\cL$ be the real span of $\cG$. The tensors in $\cG$ are symmetric because $(A+uE)^{\otimes N}$ is, and they have integer entries because the entries of the tensors in~\eqref{eq:genrank} and~\eqref{eq:genschmidt} are polynomials with integer coefficients. The set~\eqref{eq:genschmidt} contains nonzero tensors (take $j=N$), so $\cL\ne0$.

\begin{lemma}\label{lem:vanish}
\textup{(i)} If a real homogeneous polynomial $F$ of degree $N$ vanishes on $\cL$ as a functional, then it satisfies parts \textup{(b)} and \textup{(c)} of Theorem~\ref{thm:poly}. \textup{(ii)} Every element of $\cG$ has operator norm at most $(2d^2)^N$.
\end{lemma}

\begin{proof}
(i) For (b), let $\rank E\le r$ with $0<r<d$. If $r<1$, then $E=0$ and $\deg_uF(A+uE)\le0$. Otherwise let $r'=\floor r$, so that $1\le r'<d$ and $E=PP'$ for some complex matrices $P,P'$ of sizes $d\times r'$ and $r'\times d$. For $j>64N/\log(d/r')$ the tensor $[u^j](A+uPP')^{\otimes N}$ is zero if $j>N$, and otherwise it is a complex linear combination of elements of $\cG$, namely of the coefficient tensors of the monomials, with the values of the monomials as coefficients. So $[u^j]F(A+uE)=\langle F,[u^j](A+uPP')^{\otimes N}\rangle=0$ for these $j$, and $64N/\log(d/r')\le64N/\log(d/r)$. For (c), an operator $S$ with $\sr(S)\le2^{\sqrt\nu}$ is a sum $\sum_{l\le m_S}X_l\otimes X'_l$, and the same argument applies to~\eqref{eq:genschmidt}.

(ii) Let all variables and $u$ lie in the unit polydisc. A matrix with $a$ rows and $b$ columns and entries of absolute value at most $1$ has norm at most $\sqrt{ab}$. So $\norm A\le d$, $\norm{PP'}\le dr\le d^2$ and $\norm{\sum_lX_l\otimes X'_l}\le m_S\cdot tQ\cdot Q\le d^2$, since $m_S\le2^{\sqrt\nu}\le Q^2\le d$. Hence $(A+uE)^{\otimes N}$ has norm at most $(d+d^2)^N\le(2d^2)^N$ in both cases, and Cauchy's estimate applies to its coefficients.
\end{proof}

\subsection{The crossing and the restriction}\label{sec:restrict}

Put $\eta=\sqrt{60/\nu}$, so that $\eta^2\le0.015$, and fix the points
\[
\pa=(-2,\eta),\qquad\pb=(-2,-\eta),\qquad\pc=(2,-\eta),\qquad\pd=(2,\eta),\qquad\po=(0,0).
\]
The segments $\pa\pc$ and $\pb\pd$ are not parallel and cross at $\po$. The segments $\pa\pb$ and $\pc\pd$ and the part of the horizontal axis between them form a tree of length $L_1=4+4\eta\le4.5$. The diagonals have length $|\pa\pc|=|\pb\pd|=\sqrt{16+4\eta^2}$, and
\begin{equation}\label{eq:diag}
4+0.499\,\eta^2\le|\pa\pc|\le4.01,
\end{equation}
where the lower bound uses $\sqrt{1+x}\ge1+x/2-x^2/8$ for $x=\eta^2/4$ and $\eta^2\le0.032$.

We regard a tensor in $(\R^{d\times d})^{\otimes N}$ as a tensor on the four points $\pa,\pb,\pc,\pd$. Write a column index as $\gamma_i=(q_i,\tau_i,q'_i)$ and a row index as $\rho_i=(p_i,\sigma_i,p'_i)$, with $q_i,q'_i,p_i,p'_i\in\Z_3^k$ and $\tau_i,\sigma_i\in\{1,\dots,t\}$. The argument at $\pa$ is $((q_i,\tau_i))_{i\le N}$, the argument at $\pb$ is $(q'_i)_{i\le N}$, the argument at $\pd$ is $(p_i)_{i\le N}$, and the argument at $\pc$ is $((\sigma_i,p'_i))_{i\le N}$. So the formats are
\[
A_\pa=(\Z_3^k\times\{1,\dots,t\})^N,\qquad A_\pb=(\Z_3^k)^N,\qquad A_\pc=(\{1,\dots,t\}\times\Z_3^k)^N,\qquad A_\pd=(\Z_3^k)^N,
\]
the columns are indexed by the arguments at $\pa,\pb$ and the rows by the arguments at $\pc,\pd$, and the norm of the tensor on four points is the norm $\norm T$ defined above. The entry of $\Swap$ in row $(p,\sigma,p')$ and column $(q,\tau,q')$ is $[p=q'][\sigma=\tau][p'=q]$. Hence the tensor $\Cr_3=\Swap^{\otimes N}$ has the entry
\[
\Cr_3(\alpha,\beta,\gamma,\delta)=[\gamma=\varsigma(\alpha)]\,[\delta=\beta]\qquad(\alpha\in A_\pa,\ \beta\in A_\pb,\ \gamma\in A_\pc,\ \delta\in A_\pd),
\]
where $\varsigma\colon A_\pa\to A_\pc$ is the bijection that maps each coordinate $(q,\tau)$ to $(\tau,q)$.

Put $B_1=\floor{N\log(Qt)}$ and $B_2=\floor{N\log Q}$. Then $2^{B_1}\le|A_\pa|$ and $2^{B_2}\le|A_\pb|$. Fix injections $\iota_\pa\colon\{0,1\}^{B_1}\to A_\pa$ and $\iota_\pb\colon\{0,1\}^{B_2}\to A_\pb$, and put $\iota_\pc=\varsigma\circ\iota_\pa$ and $\iota_\pd=\iota_\pb$. The \emph{restriction} $\varrho$ sends a tensor $T$ with the formats above to the tensor
\[
(\varrho T)(u,v,u',v')=T(\iota_\pa u,\iota_\pb v,\iota_\pc u',\iota_\pd v'),\qquad u,u'\in\{0,1\}^{B_1},\ v,v'\in\{0,1\}^{B_2},
\]
on the same four points. We use four facts.
\begin{enumerate}[(R1)]
\item $\varrho$ is linear and maps integer tensors to integer tensors.
\item $\varrho T$ is the submatrix of $T$ on the columns $(\iota_\pa u,\iota_\pb v)$ and the rows $(\iota_\pc u',\iota_\pd v')$. So $\norm{\varrho T}\le\norm T$.
\item $\varrho(\Cr_3)(u,v,u',v')=[\varsigma\iota_\pa u'=\varsigma\iota_\pa u]\,[\iota_\pb v'=\iota_\pb v]=[u'=u]\,[v'=v]$. So $\varrho(\Cr_3)$ is the crossing $\Cr$ of Section~\ref{sec:prelim} for the segments $\pa\pc$ and $\pb\pd$ with $n_1=B_1$ and $n_2=B_2$. Its length is $L_0^{\rm bit}=(B_1+B_2)|\pa\pc|$.
\item $B_1+B_2\ge N\log d-2$. So, with $L_0=N|\pa\pc|\log d$, we have $L_0\le L_0^{\rm bit}+2|\pa\pc|\le L_0^{\rm bit}+9$.
\end{enumerate}

\subsection{Short networks for the restricted generators}

\begin{lemma}\label{lem:shortgen}
Let $N\ge132$. For every $g\in\cG$, the tensor $\varrho(g)$ is the value of a network in the plane with entries in $\{0,1\}$, with the same legs as $\varrho(\Cr_3)$ at each of the four points, and of length at most $L_0^{\rm bit}-6N$.
\end{lemma}

\begin{proof}
We first build a network for $g$ in which a wire may carry a symbol from an arbitrary finite alphabet $\mathcal A$; such a wire counts as $\log|\mathcal A|$ bits in the length. The legs are those of a tensor with the formats $A_\pa,\dots,A_\pd$. Besides $\pa,\pb,\pc,\pd,\po$ we use the points $\pe'=(-2,0)$, $\pe=(2,0)$, $\pp'=(-1,0)$ and $\pp=(1,0)$. For a sequence $\alpha=(\alpha_i)_{i\le N}$ and $J\subseteq\{1,\dots,N\}$ we write $\alpha|_J$ for the subsequence with indices in $J$, in increasing order, and $J^c$ for the complement of $J$.

\emph{The set $J$.} In both cases below, five wires $\pa\pe'$, $\pb\pe'$, $\pe'\pe$, $\pe\pc$, $\pe\pd$ carry a subset $J$ of $\{1,\dots,N\}$, coded by $N$ bits. The nodes at $\pe'$ and $\pe$ test that the subsets on their three wires are equal, and the nodes at $\pa,\pb,\pc,\pd$ test that $|J|=j$. These wires have total length $N(4+4\eta)\le4.5N$.

\emph{The case~\eqref{eq:genrank}.} Let $g$ be the coefficient of the monomial $\mu=\mu_A\mu_P\mu_{P'}$ in~\eqref{eq:genrank}, where $\mu_A$, $\mu_P$, $\mu_{P'}$ are monomials in the entries of $A$, $P$, $P'$ of degrees $N-j$, $j$, $j$. The entry of $(A+uPP')^{\otimes N}$ in row $(\rho_i)$ and column $(\gamma_i)$ is
\[
\prod_{i=1}^N\Bigl(A[\rho_i,\gamma_i]+u\sum_{e=1}^rP[\rho_i,e]\,P'[e,\gamma_i]\Bigr),
\]
so the entry of $g$ there is the number of pairs $(J,(e_i)_{i\in J})$ with $|J|=j$ and $e_i\in\{1,\dots,r\}$ such that
\begin{equation}\label{eq:multisets}
\prod_{i\notin J}A[\rho_i,\gamma_i]=\mu_A,\qquad\prod_{i\in J}P[\rho_i,e_i]=\mu_P,\qquad\prod_{i\in J}P'[e_i,\gamma_i]=\mu_{P'} .
\end{equation}
The network has, in addition to the wires for $J$, four wires from $\pa,\pb,\pc,\pd$ to $\po$, two wires from $\pa,\pb$ to $\pp'$, two wires from $\pc,\pd$ to $\pp$, and a wire $\pp'\pp$ that carries $(e_i)_{i\in J}\in\{1,\dots,r\}^j$. The node at $\pa$, with leg $\alpha\in A_\pa$, tests that the wire $\pa\po$ carries $\alpha|_{J^c}$ and the wire $\pa\pp'$ carries $\alpha|_J$; the nodes at $\pb,\pc,\pd$ do the same with their legs, with $\pp$ in place of $\pp'$ at $\pc$ and $\pd$. The node at $\po$ receives $(\rho_i)_{i\notin J}$ and $(\gamma_i)_{i\notin J}$ and tests the first equation of~\eqref{eq:multisets}. The node at $\pp'$ receives $(\gamma_i)_{i\in J}$ and $(e_i)_{i\in J}$ and tests the third equation, and the node at $\pp$ receives $(\rho_i)_{i\in J}$ and $(e_i)_{i\in J}$ and tests the second. All entries are in $\{0,1\}$, and the value is $g$. The four wires to $\po$ have length $\frac12|\pa\pc|$ each and carry $N-j$ coordinates each, with $\log(Qt)+\log Q+\log(tQ)+\log Q=2\log d$ bits per coordinate on the four wires together: length $(N-j)\cdot\frac12|\pa\pc|\cdot2\log d=(N-j)|\pa\pc|\log d$. The four wires to $\pp'$ and $\pp$ have length $\sqrt{1+\eta^2}\le1+\eta^2/2$ each and the wire $\pp'\pp$ has length $2$: with $\Delta=\log(d/r)$, their length is at most $j\bigl((2+\eta^2)\log d+2(\log d-\Delta)\bigr)$. By~\eqref{eq:diag} this is smaller than $j|\pa\pc|\log d$ by at least $j(2\Delta-0.501\,\eta^2\log d)$. Now $\eta^2\log d=(60/\nu)(2\nu+\log t)\le120+60(\log\nu)/\nu\le120.2$, so $0.501\,\eta^2\log d\le61$. Since $j\le N$ and $j>64N/\Delta$, we have $\Delta>64$, hence $2\Delta-61\ge\Delta$ and $j(2\Delta-61)\ge j\Delta>64N$. The length is therefore at most $L_0-64N+4.5N\le L_0-6.5N$.

\emph{The case~\eqref{eq:genschmidt}.} Let $g$ be the coefficient of $\mu=\mu_A\mu_X\mu_{X'}$, with $\mu_X$ and $\mu_{X'}$ monomials of degree $j$ in the entries of the $X_l$ and of the $X'_l$. In row $(p_i,\sigma_i,p'_i)_i$ and column $(q_i,\tau_i,q'_i)_i$ the entry of $g$ is the number of pairs $(J,(l_i)_{i\in J})$ with $|J|=j$ and $l_i\in\{1,\dots,m_S\}$ such that
\begin{equation}\label{eq:multisets2}
\prod_{i\notin J}A[\rho_i,\gamma_i]=\mu_A,\qquad\prod_{i\in J}X_{l_i}[(p_i,\sigma_i),(q_i,\tau_i)]=\mu_X,\qquad\prod_{i\in J}X'_{l_i}[p'_i,q'_i]=\mu_{X'} .
\end{equation}
The network has the wires for $J$, the four wires to $\po$ as before, and four more wires: $\pa\pb$ carries $(l_i)_{i\in J}$, $\pa\pd$ carries $(p_i)_{i\in J}$, $\pa\pc$ carries $(\sigma_i)_{i\in J}$ and $\pb\pc$ carries $(p'_i)_{i\in J}$. The nodes at $\pa,\pb,\pc,\pd$ test that their wires to $\po$ carry the coordinates of their legs with indices in $J^c$. The node at $\pd$ tests that the wire $\pa\pd$ carries $(p_i)_{i\in J}$, and the node at $\pc$ tests that the wires $\pa\pc$ and $\pb\pc$ carry $(\sigma_i)_{i\in J}$ and $(p'_i)_{i\in J}$. The node at $\pa$, which sees $(q_i,\tau_i)_{i\in J}$ on its leg and $(l_i)$, $(p_i)$, $(\sigma_i)$ on its wires, tests the second equation of~\eqref{eq:multisets2}; the node at $\pb$, which sees $(q'_i)_{i\in J}$, $(l_i)$ and $(p'_i)$, tests the third; and the node at $\po$ tests the first. The entries are in $\{0,1\}$ and the value is $g$. The four new wires have length at most $j\bigl(2\eta\sqrt\nu+4\nu+|\pa\pc|\log t+4\nu\bigr)$, which by~\eqref{eq:diag} is smaller than $j|\pa\pc|\log d=j|\pa\pc|(2\nu+\log t)$ by at least
\[
j\bigl(2\nu(|\pa\pc|-4)-2\eta\sqrt\nu\bigr)\ge j\bigl(2\cdot0.499\cdot60-2\sqrt{60}\bigr)\ge44j>11N .
\]
The length is therefore at most $L_0-11N+4.5N=L_0-6.5N$.

\emph{Restricting the legs.} In either network, replace the node at $\pa$ by a node with the same inner wires, a leg that carries $u\in\{0,1\}^{B_1}$, and the entries of the old node at the leg $\iota_\pa(u)$. Do the same at $\pb$, $\pc$, $\pd$ with $\iota_\pb$, $\iota_\pc$, $\iota_\pd$. The legs enter the value only through these four nodes, so the value of the new network is $\varrho(g)$, and its legs are those of $\varrho(\Cr_3)$.

\emph{Whole bits.} Finally replace each inner wire with alphabet $\mathcal A$ by a wire of $\ceil{\log|\mathcal A|}$ bits, through a fixed injection of $\mathcal A$ into the bit strings of that length; one of its two end nodes gets the entry $0$ whenever the content of the wire is not in the image. The value does not change, and the entries remain in $\{0,1\}$. There are at most $14$ inner wires, each of length at most $|\pa\pc|\le4.01$, so the length grows by less than $57$. With (R4) the length is at most $L_0-6.5N+57\le L_0^{\rm bit}-6.5N+66\le L_0^{\rm bit}-6N$, as $N\ge132$.
\end{proof}

\subsection{Transference and the conclusion}

\begin{lemma}[{\cite[Lemma~8.3]{Ant26}}]\label{lem:transfer}
Let $\Lambda$ be a lattice of full rank in a real normed space of dimension $m$, let $s>0$, and let $v$ be a linear functional that vanishes on all vectors of $\Lambda$ of norm at most $s$. Then the distance from $v$ to the dual lattice $\Lambda^*$, in the dual norm, is at most $m^{3/2}/s$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:poly}]
Let $W$ be the space of the linear functionals on $\Sym$ that vanish on $\cL$, with the norm $\norm F=\sup\{|\langle F,T\rangle|:T\in\Sym,\ \norm T\le1\}$, and let $\Lambda\subset W$ consist of the functionals with integer values on $\Sym_\Z$; by the identification above, $\Lambda$ is the set of the integer polynomials that vanish on $\cL$. As $\cL$ is spanned by integer tensors, the image $\Sym_\Z/\cL$ of $\Sym_\Z$ in $\Sym/\cL$ is a lattice of full rank, $\Lambda$ is its dual lattice and has full rank in $W$, and the dual of the normed space $W$ is $\Sym/\cL$ with the quotient norm, with dual lattice $\Lambda^*=\Sym_\Z/\cL$. The dimension of $W$ is at most $D_0$.

If $F\in W$ and $\norm A\le1$, choose a complex number $\zeta$ of absolute value $1$ with $\zeta F(A)=|F(A)|$. Then $|F(A)|=\langle F,\mathrm{Re}(\zeta A^{\otimes N})\rangle\le\norm F$, because the real part of a complex matrix of norm at most $1$ has norm at most $1$. So every $F\in\Lambda$ with $\norm F\le64^N$ has integer coefficients and satisfies (a), and by Lemma~\ref{lem:vanish} also (b) and (c).

Suppose that, for some $N$, no polynomial as in Theorem~\ref{thm:poly} exists. Then every $F\in\Lambda$ with $\norm F\le64^N$ satisfies $F(\Swap)=\langle F,\Cr_3\rangle=0$. Let $\zeta$ be real. The functional $F\mapsto\zeta\langle F,\Cr_3\rangle$ on $W$ vanishes on all vectors of $\Lambda$ of norm at most $64^N$. By Lemma~\ref{lem:transfer}, the class of $\zeta\,\Cr_3$ in $\Sym/\cL$ has distance at most $\delta_0=D_0^{3/2}64^{-N}$ from the lattice $\Sym_\Z/\cL$. Distances to a lattice and quotient norms in a finite-dimensional space are attained, so there are $Z\in\Sym_\Z$ and $U\in\cL$ with $\norm{Z-\zeta\,\Cr_3-U}\le\delta_0$.

The set $\cG$ spans $\cL\ne0$, so it contains a basis $G_1,\dots,G_D$ of $\cL$; here $1\le D\le D_0$. Put $j_0=6N$. For $0\le j\le j_0$ the previous paragraph, with $\zeta=2^{-j}$, gives $Z_j\in\Sym_\Z$ and $U_j\in\cL$ with
\[
\norm{Z_j-2^{-j}\Cr_3-U_j}\le\delta_0 .
\]
We can take $Z_0=\Cr_3$ and $U_0=0$, and $Z_{j_0}=U_{j_0}=0$ because $\norm{2^{-j_0}\Cr_3}=64^{-N}\le\delta_0$. After subtracting the same integer combination of the $G_i$ from $Z_j$ and $U_j$, we may assume that the coordinates of every $U_j$ in the basis lie in $[0,1)$. Now
\begin{equation}\label{eq:tele}
\Cr_3=\sum_{j<j_0}2^j(Z_j-2Z_{j+1}),
\end{equation}
and the integer tensor $Z_j-2Z_{j+1}$ is within $3\delta_0$ of $U_j-2U_{j+1}$, whose coordinates lie in $(-2,1)$. Rounding these coordinates to sufficiently close dyadic rationals in $[-2,1]$, we get $Z_j-2Z_{j+1}=Y_j+E_j$, where $Y_j$ is a combination of the $G_i$ with coefficients in $\Z[\frac12]\cap[-2,1]$, $\norm{E_j}\le4\delta_0$ and, by Lemma~\ref{lem:vanish}(ii), $\norm{Y_j}\le2D_0(2d^2)^N$.

Apply $\varrho$ to~\eqref{eq:tele}. By (R1) and (R3),
\[
\varrho(\Cr_3)=\sum_{j<j_0}2^j\bigl(\varrho Y_j+\varrho E_j\bigr).
\]
We check the hypotheses of Theorem~\ref{thm:short} for the crossing $\varrho(\Cr_3)$, of length $L_0^{\rm bit}$, the tree of length $L_1\le4.5$, the tensors $G'_i=\varrho(G_i)$, the tensors $\varrho Y_j$ and $\varrho E_j$, and
\[
\lambda=6N,\qquad\Gamma=2^{5MN},\qquad\delta=2^{-5N},\qquad\theta=\frac1{5M},\qquad\text{where }M=\ceil\nu .
\]
The $G'_i$ are values of networks in the plane with integer entries, with the same legs as $\varrho(\Cr_3)$ and of length at most $L_0^{\rm bit}-6N$, by Lemma~\ref{lem:shortgen}, if $N\ge132$. Each $\varrho Y_j+\varrho E_j=\varrho(Z_j-2Z_{j+1})$ is an integer tensor, and each $\varrho Y_j$ is a combination of the $G'_i$ with coefficients in $\Z[\frac12]$, by (R1). By (R2), $\sum_j\norm{\varrho Y_j}\le12N\,D_0(2d^2)^N$ and $\sum_j\norm{\varrho E_j}\le24N\,D_0^{3/2}2^{-6N}$. Since $t\le M$ and $Q^4=2^{4\nu}\le2^{4M}$, we have $2d^2\le2M^22^{4M}\le2^{5M-1}$, as $2+2\log M\le M$. Since $D_0\le(N+1)^{d^2}$ and $d$ does not depend on $N$, for large $N$ both $12N\,D_0$ and $24N\,D_0^{3/2}$ are at most $2^N$. So $\sum_j\norm{\varrho Y_j}\le\Gamma$ and $\sum_j\norm{\varrho E_j}\le\delta$ for large $N$. Finally $\theta$ is rational, and $4\,\Gamma^\theta\delta^{1-\theta}=2^{2+N-5N+N/M}\le1$. (The number $\nu$ is irrational, which is why $\theta$ is defined through $M$.)

Theorem~\ref{thm:short} gives $\theta(6N-L_1\ceil{\log D})<L_1+1$, hence $6N-4.5\ceil{\log D_0}<27.5\,M$. But $\log D_0\le d^2\log(N+1)$, so this is false for large $N$. Hence a polynomial as in Theorem~\ref{thm:poly} exists for every sufficiently large $N$.
\end{proof}

\section{The composed polynomial: proof of Lemma 3.2}\label{app:G}

Let $k$, $t$, $N$, $F$ be as in Lemma~\ref{lem:G}.

\begin{proof}[Proof of (a)]
For $x\in\Z_3^k$ let $D_x$ be the diagonal $Q\times Q$ matrix with entries $\omega^{x\cdot y}$, $y\in\Z_3^k$. For $b\in\Z_3^k$ we have $K^{-1}e_b=3^{-k/2}\sum_y\omega^{-b\cdot y}e_y$, hence $D_xK^{-1}e_b=3^{-k/2}\sum_y\omega^{-(b-x)\cdot y}e_y=K^{-1}e_{b-x}$, and $KD_xK^{-1}e_b=e_{b-x}$. So $K_2\chi_3K_2^{-1}$ maps $e_x\otimes v\otimes e_y$ to $e_x\otimes v\otimes e_{y-x}$. In the same way $D_yKe_a=3^{-k/2}\sum_x\omega^{(a+y)\cdot x}e_x=Ke_{a+y}$, so $K_1^{-1}\chi_3K_1$ maps $e_x\otimes v\otimes e_y$ to $e_{x+y}\otimes v\otimes e_y$. Applying the three factors of $\Phi_3(\chi_3)$ from right to left and then $N_2$, the indices $(x,y)$ of a basis vector $e_x\otimes v\otimes e_y$ change as
\[
(x,y)\mapsto(x,y-x)\mapsto(y,y-x)\mapsto(y,-x)\mapsto(y,x),
\]
while $v$ is unchanged. Hence $\Phi_3(\chi_3)=\Swap$, and $G_3(\chi_3)=F(\Swap)$ is a nonzero integer, because $F$ has integer coefficients and $\Swap$ has entries in $\{0,1\}$. Since $K$ is unitary and $N_2$ is a permutation matrix, $\norm{\Phi_3(M)}\le\norm M^3$. For $M\ne0$, homogeneity and Theorem~\ref{thm:poly}(a) give $|G_3(M)|=\norm M^{3N}|F(\Phi_3(M)/\norm M^3)|\le64^N\norm M^{3N}$; and $G_3(0)=0$.
\end{proof}

\begin{proof}[Proof of (b)]
Let $R=\sr(L)$ and write $L=\sum_{i\le R}X_i\otimes X'_i$ as after~\eqref{eq:blocksr}. Conjugating by $K_2$ or by $K_1$ keeps the number of terms, $\sr(N_2)=1$, and the Schmidt rank is submultiplicative. So $S=\Phi_3(L)$ has $\sr(S)\le R^3\le2^{\sqrt\nu}$. Write the three conjugated factors of $\Phi_3(L+E)$ as $X+\epsilon_1$, $Y+\epsilon_2$, $Z+\epsilon_3$, where $X,Y,Z$ are the factors of $\Phi_3(L)$ and each $\epsilon_i$ is a conjugate of $E$. Then
\[
E'=\Phi_3(L+E)-S=N_2\bigl(\epsilon_1(Y+\epsilon_2)(Z+\epsilon_3)+X\epsilon_2(Z+\epsilon_3)+XY\epsilon_3\bigr)
\]
has rank at most $3\rank E\le3\varepsilon_0d$. Put $r=3\varepsilon_0d=d/2^{256}$, so that $64N/\log(d/r)=N/4$. By Theorem~\ref{thm:poly}(b) and~(c), for every complex matrix $A$ the polynomial $F(A+uS+vE')$ has degree at most $N/4$ in $u$ and degree at most $N/4$ in $v$. Hence $F(A+u(S+E'))$ has degree at most $N/2$ in $u$. Let $H_e(A)$ be the sum of the terms of degree $e$ in $A$ of the polynomial $A\mapsto F(S+E'+A)$. As $F$ is homogeneous of degree $N$, $F(A+u(S+E'))=\sum_eu^{N-e}H_e(A)$, so $H_e=0$ for $e<N/2$. Now let $Y$ be block-diagonal and substitute $A=\Phi_3(L+E+Y)-\Phi_3(L+E)$, whose entries are polynomials in the entries of $Y$ without constant term. We get $G_3(L+E+Y)=\sum_{e\ge N/2}H_e(A)$, a polynomial in $Y$ without terms of degree less than $N/2$.
\end{proof}

\begin{proof}[Proof of (c)]
\emph{The Smith form.} Let $F_3=(\omega^{ab})_{a,b\in\{0,1,2\}}$. Subtracting the first row from the other two rows, and then the first column from the other two columns, turns $F_3$ into the block matrix with blocks $1$ and
\[
\begin{pmatrix}\omega-1&\omega^2-1\\ \omega^2-1&\omega-1\end{pmatrix}=\pw\begin{pmatrix}-1&\omega^2\\ \omega^2&-1\end{pmatrix},
\]
using $\omega-1=-\pw$ and $\omega^2-1=(\omega-1)(\omega+1)=\pw\,\omega^2$. Adding $\omega^2$ times the first row of the last matrix to its second row, and then $\omega^2$ times its first column to its second column, gives the diagonal matrix with entries $-1$ and $\omega-1=-\pw$. So $F_3=U_1\,\mathrm{diag}(1,\pw,\pw^2)\,V_1$ with matrices $U_1,V_1$ that are invertible over $\Z[\omega]$. Taking Kronecker powers, $(\omega^{a\cdot b})_{a,b\in\Z_3^k}=F_3^{\otimes k}=U\,\mathrm{diag}(\pw^{e(z)})_{z\in\{0,1,2\}^k}\,V$ with $U=U_1^{\otimes k}$ and $V=V_1^{\otimes k}$ invertible over $\Z[\omega]$ and $e(z)=z_1+\dots+z_k$. Since $\pw^2=1-2\omega+\omega^2=-3\omega$, we have $3=-\omega^2\pw^2$, and, as $k$ is even, $3^{k/2}=(-\omega^2)^{k/2}\pw^k$. Therefore
\begin{equation}\label{eq:Ksmith}
K=\epsilon\,U\,\mathrm{diag}\bigl(\pw^{e(z)-k}\bigr)_{z}\,V,\qquad K^{-1}=\overline K=K\Pi_-=\epsilon\,U\,\mathrm{diag}\bigl(\pw^{e(z)-k}\bigr)_{z}\,(V\Pi_-),
\end{equation}
where $\epsilon=(-\omega^2)^{-k/2}$ is a unit of $\Z[\omega]$ and $\Pi_-$ is the permutation matrix of $b\mapsto-b$ on $\Z_3^k$; the middle equality holds because $\overline{\omega^{a\cdot b}}=\omega^{a\cdot(-b)}$.

\emph{Truncation.} For $i\ge0$ put $k_i=2^{i+1}\ceil{\sqrt k}$. Define $\Phi_{3,i}$ like $\Phi_3$, but in each of the six occurrences of $K$ or $K^{-1}$ replace by zero, in the diagonal matrix of~\eqref{eq:Ksmith}, the entries with $e(z)<k-k_i$. A truncated occurrence, multiplied by $\pw^{k_i}$, has entries in $\Z[\omega]$. So the entries of $\pw^{6k_i}\Phi_{3,i}(M)$ are polynomials in the entries of $M$ with coefficients in $\Z[\omega]$; we say that $\pw^{6k_i}\Phi_{3,i}$ is integral. Also $\Phi_{3,i}=\Phi_3$ when $k_i>k$. For uniformly random $z\in\{0,1,2\}^k$ the number $e(z)$ is a sum of $k$ independent terms with values in $[0,2]$ and mean $1$. By Hoeffding's inequality, $\Pr[e(z)<k-k_i]\le\exp(-2k_i^2/(4k))\le\exp(-2\cdot4^i)$. Changing the truncation level from $i$ to $i+1$ in one occurrence changes that occurrence by an operator of rank at most $\exp(-2\cdot4^i)Q\cdot tQ$. Changing the six occurrences one at a time, we see that for every $M$ the matrix
\[
\Theta_i=\Phi_{3,i+1}(M)-\Phi_{3,i}(M)
\]
has rank at most $6\exp(-2\cdot4^i)\,d$, which is at most $d/2^{4^i}$ for $i\ge1$, since $6e^{-8}\le2^{-4}$ and the ratio of the two sides decreases with $i$. Moreover $\pw^{6k_{i+1}}\Theta_i$ is integral.

\emph{The denominators.} Let $i_1$ be such that $k_{i_1}>k$, and let $u_0,\dots,u_{i_1-1}$ be variables. By Theorem~\ref{thm:poly}(b) with $r=d/2^{4^i}$, the polynomial $F\bigl(\Phi_{3,0}(M)+\sum_{i<i_1}u_i\Theta_i\bigr)$ has degree at most $64N/4^i$ in $u_i$ for $i\ge1$; for $i=0$ its degree is at most $N\le64N$. Its coefficient of $\prod_iu_i^{j_i}$ is an integer combination of products of $N-\sum_ij_i$ entries of $\Phi_{3,0}(M)$ and of $j_i$ entries of $\Theta_i$ for each $i$. Multiplied by $\pw$ to the power $6k_0N+\sum_i6k_{i+1}j_i$, such a product is integral. For a nonzero coefficient this exponent is at most
\[
6k_0N+\sum_{i\ge0}6\cdot2^{i+1}k_0\cdot\frac{64N}{4^i}=6k_0N+1536\,k_0N=1542\,k_0N=e_* ,
\]
because $k_0=2\ceil{\sqrt k}$. Setting all $u_i=1$ gives $F(\Phi_{3,i_1}(M))=F(\Phi_3(M))=G_3(M)$. So $\pw^{e_*}G_3$ has coefficients in $\Z[\omega]$. Finally $|\pw|^2=(1-\omega)(1-\overline\omega)=3$, so $|\pw^{e_*}|=3^{e_*/2}=3^{1542\ceil{\sqrt k}N}\le2^{2445\ceil{\sqrt k}N}=2^{gN}$, because $3^{1542}<2^{2445}$.
\end{proof}

\section{Matrices of low rank with phases: proof of Theorem 3.3}\label{app:sign}

The proof follows that of~\cite[Theorem~10.1]{Ant26}. The differences are the vote in Step~1, the factor $3^m$ in the numbers $R_j$ of Step~3, the treatment of the phases in Step~5 and the ring $\Z[\omega]$ in Lemma~\ref{lem:round}. Throughout, $k$ is even, $\nu=k\log3$, and block-diagonal matrices and $G_3$ are as in Section~\ref{sec:ingredients}.

\subsection{Four lemmas}

\begin{lemma}\label{lem:round}
Let $\nu\ge4000$ and let $t$, $N$, $F$ be as in Lemma~\ref{lem:G}. Let $M_z$ be a block-diagonal matrix whose entries are polynomials with integer coefficients in a vector $z$ of variables, and let $h,\mu>0$. Suppose that for every $z$ in the unit polydisc we have $\norm{M_z}\le2^g$, and there is a block-diagonal matrix $M'$, which may depend on $z$, with $\norm{M_z-M'}\le2^{-h}$ and $\mult(G_3,M')\ge\mu N$. Then $\mult(G_3,M_z)\ge(\mu-5g/h)N$ for every complex vector $z$.
\end{lemma}

\begin{proof}
Let $z$ and the entries of the block-diagonal matrix $Y$ lie in the unit polydisc, so that $\norm Y\le t$, and let $M'$ be as in the hypothesis for this $z$. Put
\[
f(u,v)=G_3\bigl(M'+v\,2^h(M_z-M')+uY\bigr).
\]
For $|u|,|v|\le1$ the argument has norm at most $(2^g+1)+1+t\le2^{g+1}$, so $|f(u,v)|\le64^N2^{3(g+1)N}\le2^{4gN}$ by Lemma~\ref{lem:G}(a), as $g\ge9$. Since the argument is $M'$ plus a matrix that is linear and homogeneous in $(u,v)$, $f$ has no term of degree less than $\mu N$. Hence, for each $j$, the polynomial $[u^j]f$ in $v$ is bounded by $2^{4gN}$ on the disc $|v|\le1$, by Cauchy's estimate, and vanishes to order at least $\mu N-j$ at $v=0$. As $f(u,2^{-h})=G_3(M_z+uY)$, the Schwarz lemma at $v=2^{-h}$ gives, for $j\le\mu N$,
\[
\bigl|[u^j]\,G_3(M_z+uY)\bigr|\le2^{4gN-h(\mu N-j)},
\]
which is less than $2^{-gN}$ if $j<(\mu-5g/h)N$. For such $j$, the polynomial $\pw^{e_*}[u^j]G_3(M_z+uY)$ in the variables $(z,Y)$ has coefficients in $\Z[\omega]$, by Lemma~\ref{lem:G}(c), and its supremum on the unit polydisc is less than $|\pw^{e_*}|2^{-gN}\le1$. By Cauchy's estimate all its coefficients have absolute value less than $1$. A nonzero element $a+b\omega$ of $\Z[\omega]$, with integers $a,b$, has $|a+b\omega|^2=a^2-ab+b^2\ge1$. So all coefficients are zero: for $j<(\mu-5g/h)N$, the part $[u^j]G_3(M_z+uY)$ of $G_3(M_z+Y)$ that is homogeneous of degree $j$ in $Y$ vanishes for every complex $z$.
\end{proof}

\begin{lemma}[{\cite[Lemma~10.3]{Ant26}}]\label{lem:inverse}
Let $f$ be a scalar function of $(x,y)$ without zeros, and let $\delta>0$. There are a polynomial $\Pi$ of degree less than $t$, whose coefficients are $t\times t$ matrices, and a block-diagonal matrix $E$ with blocks of rank $1$, such that $\norm{1/f-\Pi(f)-E}\le\delta$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~10.4]{Ant26}}]\label{lem:newman}
Let $w\ge1$, and let $\kappa\ge2$ be an even integer. There is a real rational function of degree at most $\kappa(\ceil w+1)$, with positive denominator and values in $[-1,1]$ on the real line, that differs from $\sign(s)$ by at most $2\cdot3^{-\kappa}$ whenever $1\le|s|\le2^w$.
\end{lemma}

\begin{lemma}\label{lem:srbound}
Let $P_1,\dots,P_m$ be scalar functions of $(x,y)$ of Schmidt rank at most $R$, and let $\Pi$ be a polynomial in $m$ variables of degree at most $D$ whose coefficients are complex $t\times t$ matrices. Then $\sr\bigl(\Pi(P_1,\dots,P_m)\bigr)\le(mR+1)^{D}$.
\end{lemma}

\begin{proof}
Write $P_i(x,y)=\sum_{l\le R}a_{il}(x)b_{il}(y)$. For each $x$, the block $\Pi(P_1,\dots,P_m)(x,y)$ is a combination, with matrix coefficients that depend on $x$, of the monomials of degree at most $D$ in the $mR$ functions $b_{il}$ of $y$. There are $\binom{mR+D}{D}\le(mR+1)^{D}$ such monomials. This is the inequality displayed before Lemma~9.1 in~\cite[Section~9.1]{Ant26}.
\end{proof}

\subsection{Proof of Theorem 3.3}

Let $\Lambda=\gamma^{-6}\log(2/\gamma)(\log B)^2\log(2R/\gamma)$. The hypothesis gives $\gamma\le|\beta|\le1$, so $\Lambda\ge1$. We show that $\Lambda\ge c\,\nu^{1/4}$ for a sufficiently small absolute constant $c\le2^{-64}$; as $\nu\ge k$, this proves the theorem. Suppose that $\Lambda<c\,\nu^{1/4}$. Then $\nu>c^{-4}\ge4000$. All constants implied by the notation $O(\cdot)$ in this proof are absolute.

\paragraph{Step 1: amplification.} Take $m=\ceil{16\gamma^{-2}\ln(16/\varepsilon_0)}$ independent copies $(P_i,\phi_i,\phi'_i)$ of the triple, and put $\psi_i(x,y)=\omega^{\phi_i(x)+\phi'_i(y)}$. For $\sigma\in\{1,-1\}^m$ and a vector $\psi=(\psi_1,\dots,\psi_m)$ of cube roots of unity let $\vote_3(\sigma;\psi)$ be the cube root of unity nearest to $\beta^{-1}\frac1m\sum_i\sigma_i\psi_i$, with ties broken by a fixed rule. Fix $(x,y)$ and put $\Xi=\frac1m\sum_i\sign P_i(x,y)\,\psi_i(x,y)$, so that $\E\,\Xi=\beta\omega^{x\cdot y}$ by~\eqref{eq:signhyp}. The real parts of the $m$ summands are independent with values in $[-1,1]$, and so are the imaginary parts. By Hoeffding's inequality with $\lambda=m\gamma/(2\sqrt2)$, each of $|\mathrm{Re}(\Xi-\E\,\Xi)|$ and $|\mathrm{Im}(\Xi-\E\,\Xi)|$ is at least $\gamma/(2\sqrt2)$ with probability at most $2\exp(-m\gamma^2/16)$. So $|\Xi-\beta\omega^{x\cdot y}|<\gamma/2$ except with probability at most $4\exp(-m\gamma^2/16)\le\varepsilon_0/4$. In that case $|\Xi/\beta-\omega^{x\cdot y}|<\frac12$, while the other two cube roots of unity, at distance $\sqrt3$ from $\omega^{x\cdot y}$, are at distance more than $\sqrt3-\frac12>\frac12$ from $\Xi/\beta$; so the vote equals $\omega^{x\cdot y}$. By averaging over $(x,y)$, we can fix the $m$ triples so that
\begin{equation}\label{eq:vote}
\vote_3\bigl(\sign P_1(x,y),\dots,\sign P_m(x,y);\psi_1(x,y),\dots,\psi_m(x,y)\bigr)=\omega^{x\cdot y}
\end{equation}
for all but an $\varepsilon_0/4$ fraction of the pairs $(x,y)$. From now on the $P_i$ are fixed real matrices of rank at most $R$ with entries of absolute value in $[1,2^B]$, and $m=O(\gamma^{-2})$.

\paragraph{Step 2: binary search.} Put $w=\nu^{1/4}\log B$ and $w'=8mw/\varepsilon_0$; then $w\ge1$. A given real number is within distance $w$ of a uniformly random translate $\cT$ of $w'\Z$ with probability $2w/w'=\varepsilon_0/(4m)$. Call $(x,y)$ \emph{good} if~\eqref{eq:vote} holds and all $m$ numbers $\log|P_i(x,y)|$ have distance at least $w$ from $\cT$. Fix $\cT$ so that all but an $\varepsilon_0/2$ fraction of the pairs are good. The points of $\cT$ divide the line into intervals, of which at most $B+2$ meet $[0,B]$. So binary search finds the intervals that contain the $m$ numbers $\log|P_i(x,y)|\in[0,B]$ by a complete binary decision tree of depth
\[
\ell=m\ceil{\log(B+2)}
\]
whose queries have the form `is $|P_i(x,y)|<\tau$?' with $\log\tau\in\cT$. For a vertex $v$ of the tree, let $Z_v$ be the set of good pairs that reach $v$.

\paragraph{Step 3: parameters.} Let $t$ be the least power of $2$ with $t\ge2(\ell+1)/\varepsilon_0$; note that $t>2^{256}$. Put $\xi=\frac12(28\cdot64)^{-4}$, let $\kappa$ be the least even integer with $2\cdot3^{-\kappa}\le\xi/m$, so that $\kappa\ge2$, and put
\[
h=20g\ell,\qquad D_1=\Bigl\lceil\frac{h+g+2}{2w}\Bigr\rceil,\qquad D_2=m\kappa(\ceil{w'}+1),\qquad R_j=3^m\,(mR+2)^{(D_2+3(\ell-j)D_1)t}
\]
for $0\le j\le\ell$. Then $m=O(\gamma^{-2})$, both $\ell$ and $t$ are $O(m\log B)$, $D_1=O(m\,\nu^{1/4})$ because $g=O(\sqrt\nu)$, and $D_2=O(m^2\log(2m)\,\nu^{1/4}\log B)$. Hence $t=O(\Lambda)$ and
\[
\log R_0=m\log3+O\bigl(\nu^{1/4}m^3\log(2m)(\log B)^2\log(mR+2)\bigr)=O(\nu^{1/4}\Lambda).
\]
As $\Lambda<c\,\nu^{1/4}$, if $c$ is small enough, then $t\le\nu$ and $R_0\le2^{\sqrt\nu/3}$. We also take $c\le2^{-64}$, as Theorem~\ref{thm:sign} states; a smaller constant only weakens the conclusion. None of these parameters depends on $N$. We now take $N$ and $F$ as in Theorem~\ref{thm:poly} for these $k$ and $t$, and $G_3$ as in Section~\ref{sec:ingredients}; Lemmas~\ref{lem:G} and~\ref{lem:round} apply.

\paragraph{Step 4: induction on the depth.} Let $\cX_j$ be the set of block-diagonal matrices $M$ such that for every vertex $v$ of depth $j$ there is a block-diagonal matrix $L_v$ with
\[
\sr(L_v)\le R_j\qquad\text{and}\qquad\rank\bigl(M(x,y)-L_v(x,y)\bigr)\le\ell+1-j\quad\text{for all }(x,y)\in Z_v .
\]
We claim that
\begin{equation}\label{eq:mult}
\mult(G_3,M)\ge\Bigl(\frac12-\frac j{4\ell}\Bigr)N\qquad\text{for all }M\in\cX_j\text{ and }0\le j\le\ell .
\end{equation}
For $j=0$ and the root $v$, the set $Z_v$ consists of all good pairs, so $\rank(M-L_v)\le(\ell+1)Q^2+\frac{\varepsilon_0}2Q^2t\le\varepsilon_0d$, and Lemma~\ref{lem:G}(b) applies with $L=L_v$, since $\sr(L_v)\le R_0\le2^{\sqrt\nu/3}$.

Assume~\eqref{eq:mult} for some $j<\ell$. The set $\cX_{j+1}$ is the image of a polynomial map $z\mapsto M_z$ with integer coefficients. The variables $z$ are: for each vertex $v$ of depth $j+1$, the entries of the values of the functions $A_i,b_i$ in a decomposition~\eqref{eq:blocksr} of $L_v$ into $R_{j+1}$ terms; for each good pair, the entries of two matrices of sizes $t\times(\ell-j)$ and $(\ell-j)\times t$, whose product is the block of $M_z-L_v$ at this pair for the vertex $v$ of depth $j+1$ that the pair reaches; and the entries of the blocks at the pairs that are not good. Fix $z$ in the unit polydisc. Then $\norm{L_v}\le tR_0$ for every vertex $v$ of depth $j+1$ and $\norm{M_z}\le t(R_0+t)$, and $t(R_0+t)\le2\nu\,2^{\sqrt\nu/3}\le2^{\sqrt\nu}\le2^g$.

Let $v$ be a vertex of depth $j$ with query $|P_i|<\tau$, and let $v_1$ and $v_0$ be its children for the answers yes and no. On $Z_v$, up to blocks of rank at most $\ell-j$, the matrix $M_z$ equals
\[
L_{v_0}+(L_{v_1}-L_{v_0})\,[\,|P_i|<\tau\,].
\]
At a good pair, $|P_i|/\tau$ is at most $2^{-w}$ or at least $2^w$. So the indicator differs from $1/f$, where $f=1+(P_i/\tau)^{2D_1}\ge1$, by at most $2^{-2D_1w}\le2^{-h-g-2}$. Apply Lemma~\ref{lem:inverse} to $f$ with $\delta=2^{-h-g-2}$, obtaining $\Pi$ and $E$, and put
\[
L_v=L_{v_0}(I_t-\Pi(f))+L_{v_1}\Pi(f).
\]
Both $\Pi(f)$ and $I_t-\Pi(f)$ are polynomials of degree less than $2D_1t$ in $P_i$, so by Lemma~\ref{lem:srbound} and submultiplicativity $\sr(L_v)\le2R_{j+1}(mR+2)^{2D_1t}\le R_j$. On $Z_v$ the indicator equals $\Pi(f)+E$ up to a block of norm at most $2^{-h-g-1}$, and $\norm{L_{v_1}-L_{v_0}}\le2tR_0\le2^{g+1}$. Hence on $Z_v$ the matrix $M_z$ is within $2^{-h}$ of $L_v$ plus blocks of rank at most $\ell+1-j$. Subtracting from $M_z$ the differences on all sets $Z_v$, for the vertices $v$ of depth $j$, gives a matrix $M'\in\cX_j$ with $\norm{M_z-M'}\le2^{-h}$, and $\mult(G_3,M')\ge(\frac12-\frac j{4\ell})N$ by~\eqref{eq:mult}. As $5g/h=1/(4\ell)$, Lemma~\ref{lem:round} gives~\eqref{eq:mult} on all of $\cX_{j+1}$. (The conclusion is needed for unbounded $z$, since there is no bound on the coefficients of $\Pi$.)

\paragraph{Step 5: the leaves.} Let $v$ be a leaf. On $Z_v$, each $|P_i|$ lies in a fixed interval $[\tau_i,2^{w'}\tau_i]$. Lemma~\ref{lem:newman}, with $w'$ in place of $w$, gives real rational functions $r_i(P_i/\tau_i)=p_i(P_i)/q_i(P_i)$, with polynomials $p_i,q_i$ of degree at most $\kappa(\ceil{w'}+1)$ and $q_i>0$, with values in $[-1,1]$ and within $\xi/m$ of $\sign P_i$ on $Z_v$.

For a fixed vector $\psi$ of $m$ cube roots of unity let $\Upsilon_\psi$ be the multilinear extension to $[-1,1]^m$ of the function $\sigma\mapsto\vote_3(\sigma;\psi)$ on $\{1,-1\}^m$. For $\sigma\in[-1,1]^m$, $\Upsilon_\psi(\sigma)$ is the expectation of $\vote_3(\sigma';\psi)$ for a random $\sigma'\in\{1,-1\}^m$ with independent coordinates and $\Pr[\sigma'_i=1]=(1+\sigma_i)/2$, and the partial derivative of $\Upsilon_\psi$ in $\sigma_i$ is such an expectation of half the difference of two values of $\vote_3$; so it has absolute value at most $1$. Hence $|\Upsilon_\psi(r_1,\dots,r_m)-\vote_3(\sign P_1,\dots,\sign P_m;\psi)|\le\sum_i|r_i-\sign P_i|\le\xi$ on $Z_v$. By~\eqref{eq:vote}, the function $(x,y)\mapsto\Upsilon_{\psi(x,y)}\bigl(r_1(P_1/\tau_1),\dots,r_m(P_m/\tau_m)\bigr)$, with $\psi(x,y)=(\psi_1(x,y),\dots,\psi_m(x,y))$, is within $\xi$ of $\omega^{x\cdot y}$ on $Z_v$.

Write $\Upsilon_\psi(\sigma)=\sum_{S\subseteq\{1,\dots,m\}}c_S(\psi)\prod_{i\in S}\sigma_i$. Each coefficient $c_S$ is a function on the group of the vectors of $m$ cube roots of unity, hence a linear combination of its $3^m$ characters $\psi\mapsto\prod_i\psi_i^{\varepsilon_i}$, $\varepsilon\in\{0,1,2\}^m$. Therefore the function above equals $f_1/f_2$ with
\[
f_2=\prod_{i=1}^mq_i(P_i)>0,\qquad f_1=\sum_{\varepsilon\in\{0,1,2\}^m}\Psi_\varepsilon\,f_{1,\varepsilon}(P_1,\dots,P_m),\qquad\Psi_\varepsilon(x,y)=\prod_{i=1}^m\psi_i(x,y)^{\varepsilon_i},
\]
where each $f_{1,\varepsilon}$ is a polynomial of degree at most $D_2$ with complex coefficients, and $f_2$ is a polynomial of degree at most $D_2$ in $P_1,\dots,P_m$. The function $\Psi_\varepsilon(x,y)=\omega^{\sum_i\varepsilon_i\phi_i(x)}\,\omega^{\sum_i\varepsilon_i\phi'_i(y)}$ has Schmidt rank $1$. By Lemma~\ref{lem:inverse}, applied to $f_2$ with $\delta$ small enough, there are $\Pi_2$ and $E_2$ such that $f_1/f_2$ is within $\xi$ of $f_1\Pi_2(f_2)+f_1E_2$ on $Z_v$, and $f_1E_2$ has blocks of rank at most $1$. By Lemma~\ref{lem:srbound}, applied to the polynomials $f_{1,\varepsilon}\Pi_2(f_2)$ of degree at most $D_2t$,
\[
\sr\bigl(f_1\Pi_2(f_2)\bigr)\le3^m(mR+1)^{D_2t}\le R_\ell .
\]
Let $M$ be the block-diagonal matrix that equals $f_1\Pi_2(f_2)+f_1E_2$ on $Z_v$ for each leaf $v$ (with $f_1,f_2,\Pi_2,E_2$ chosen for this leaf) and equals $\chi_3$ at the pairs that are not good. Then $M\in\cX_\ell$ and $\norm{M-\chi_3}\le2\xi$.

By Lemma~\ref{lem:G}(a), the polynomial $u\mapsto G_3\bigl(M+u(\chi_3-M)/(2\xi)\bigr)$ is bounded by $64^N3^{3N}=(27\cdot64)^N$ for $|u|\le1$, because its argument has norm at most $\norm M+1\le3$. By~\eqref{eq:mult} with $j=\ell$, it vanishes to order at least $N/4$ at $u=0$. The Schwarz lemma at $u=2\xi=(28\cdot64)^{-4}$ gives
\[
1\le|G_3(\chi_3)|\le(27\cdot64)^N(2\xi)^{N/4}=(27/28)^N<1,
\]
where the first inequality holds because $G_3(\chi_3)$ is a nonzero integer. This contradiction shows that $\Lambda\ge c\,\nu^{1/4}\ge c\,k^{1/4}$. \qed

\section*{Status}

Version~1, December 2026. No machine-checked proof (in Lean or another proof assistant) of the results of this note exists; Theorem~\ref{thm:short}, which the proof uses as given, is formalized in Lean in~\cite{Ant26}. The proofs have not been refereed; the checks that were made are described in the AI use statement. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Opus~5.5 posed the question of carrying the theorem of~\cite{Ant26} over to the modulus $3$, found and wrote the proofs, Claude Sonnet~5.5 helped to plan them, and Claude Fable~5.2 wrote this text from those proofs. The OpenAI model gpt-6.2-sol, through the Codex command-line tool, checked the proofs in the author's working files, and then this whole note, against the cited statements of~\cite{Ant26}, without access to the reasoning behind them, and separate runs of Claude models confirmed and repaired what it found. These checks are not peer review.

\end{document}